\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\usepackage{enumitem}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Parisi's Replica Symmetry Breaking Proved for Kac Spin Glasses in Every Dimension},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\title[Replica Symmetry Breaking for Kac Spin Glasses]{Parisi's Replica Symmetry Breaking Proved for Kac Spin Glasses in Every Dimension}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\small \href{https://doi.org/10.5281/zenodo.25322416}{December 17, 2026, 21:01 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GCFMT.BGVWT}{mathpreprints.org/GCFMT.BGVWT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Franz and Toninelli (2004) proved that the free energy of finite-dimensional Kac spin glasses converges to the Sherrington--Kirkpatrick (SK) Parisi free energy as the interaction range $R \to \infty$, whereas their overlap theorem required added random perturbations. We resolve the unperturbed zero-field Kac model in every dimension $d \ge 1$ and at every $\beta > 1$ for all smooth, even, nonnegative, compactly supported profiles with nonnegative Fourier transform (zeros allowed). As $R \to \infty$ with torus side $L \gg R^{1+c}$ ($0 < c < a(d)/12$, $a(d) = 7d/(7d+10)$), on growing cubic windows of diameter $O(R^{1+c})$ the multi-replica overlap array converges to the symmetrized SK Ruelle cascade, yielding full replica symmetry breaking, ultrametricity, Poisson--Dirichlet clusters, and exact non-self-averaging variance. We also identify limiting quenched spin laws and infinite-volume Gibbs measures, prove zero-field temperature chaos on all growing cubic windows, and transfer every result to infinite-volume-first limits including Aizenman--Wehr metastates. The key inputs are a free-energy rate $O(R^{-a(d)})$ and a heat-semigroup gradient bound.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_kac-spin-glass-frsb/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:01 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25322416}{doi:10.5281/zenodo.25322416} (latest \href{https://doi.org/10.5281/zenodo.25322415}{25322415}) $\cdot$ \href{https://github.com/david44hello/paper_kac-spin-glass-frsb/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.03666}{Hexagon 2612.03666}
\item \textbf{2026-12-18, 17:41 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25393623}{doi:10.5281/zenodo.25393623} $\cdot$ \href{https://github.com/david44hello/paper_kac-spin-glass-frsb/tree/v2}{GitHub v2}
\item \textbf{2026-12-22, 20:48 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25542436}{doi:10.5281/zenodo.25542436} $\cdot$ \href{https://github.com/david44hello/paper_kac-spin-glass-frsb/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 11:00 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25557561}{doi:10.5281/zenodo.25557561} $\cdot$ \href{https://github.com/david44hello/paper_kac-spin-glass-frsb/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_kac-spin-glass-frsb/tree/v4/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-23-000101&version=1} ). 18 of 38 checked statements are proved unconditionally (the bound $a(d) \ge 7/17$, the existence of admissible profiles, of the limit $P_\beta$, of the Gaussian field in Theorem~\ref{thm:main-spins} and of the limits in Corollary~\ref{cor:inf-vol-first} for one and for two temperatures, the uniqueness of the limiting array in Theorem~\ref{thm:main-array}(a), the existence of the Parisi diffusion, the three statements that limits taken jointly with the disorder and states sampled from a metastate are covered by Corollary~\ref{cor:inf-vol-first}, and seven small lemmas that the definitions need), and 20 (Theorems~\ref{thm:main-rate-grad}, \ref{thm:main-array}, \ref{thm:main-spins} and~\ref{thm:main-chaos} and Corollary~\ref{cor:inf-vol-first}, with the existence of the directing measure on the sphere) are proved from cited theorems passed as theorem inputs (not formalized in Lean, and not custom Lean axioms): \cite[Theorem~1.1]{AL7/10} (the only one for Theorem~\ref{thm:main-rate-grad}), \cite[Lemmas~3.4, 5.3 and~B.1 and Proposition~5.4]{AL26}, and \cite[Theorem~1.1]{Lop26}. The theorems hold for every minimizer $\mu_\beta$ of the Parisi functional whose Parisi equation has a solution with the bounds of~\cite[Section~2]{AL26}. For the clusters in Theorem~\ref{thm:main-array}(a) Lean proves the law of the random partition. That its ranked frequencies have the law $\mathrm{PD}(\mu_\beta([0,q]), 0)$ is not formalized.}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

A basic question in mathematical statistical mechanics is whether the replica-symmetry-breaking (RSB) phase of the mean-field Sherrington--Kirkpatrick (SK) spin glass survives in spatially extended finite-dimensional spin glasses with short-range interactions. One rigorous bridge between mean-field theory and finite-range systems is the \emph{Kac limit}, which Franz and Toninelli~\cite{FT04} studied for Gaussian spin glasses after Guerra and Toninelli~\cite{GT03}. In this limit, spins lie on a $d$-dimensional lattice and interact over a finite range $R$; we first send $L \to \infty$ at fixed $R$, and we then send $R \to \infty$.

For radial autocorrelation potentials, all even $p$-spin interactions, and any external field $h$, Franz and Toninelli~\cite{FT04} showed that as $R \to \infty$ the infinite-volume Kac free energy converges to the mean-field Parisi free energy (which is the SK value $P_\beta$ when $p = 2$ and $h = 0$). They also showed that if we add random Kac-type perturbations to the Hamiltonian, then the averaged two-replica local overlap law converges at scale $R$ for almost every perturbation vector. They explain~\cite[Section~II]{FT04} that their perturbed overlap theorem does not imply the corresponding unperturbed result, which remained open, and for more than two replicas they outline a perturbed approach.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_kac_scales.pdf}
\caption{Unperturbed zero-field Gaussian Kac spin glasses at $\beta > 1$ across spatial dimensions $d \ge 1$ and window diameters $R^\alpha$ ($\alpha \ge 0$). \textbf{(a)}~Previously known: Franz and Toninelli~\cite{FT04} proved qualitative convergence of the unperturbed free energy to $P_\beta$ with no rate, while unperturbed overlaps remained open (their two-replica overlap convergence at scale~$R$ required added random perturbations). \textbf{(b)}~Proved in this paper: we obtain the quantitative free-energy rate $R^{-a(d)}$ with $a(d) = 7d/(7d+10)$ (Theorem~\ref{thm:main-rate-grad}(a)) and establish unperturbed synchronization to the full SK Parisi cascade, ultrametricity, and quenched spin laws for all window scales below the strict super-range boundary $R^{1+a(d)/12}$ (Theorems~\ref{thm:main-array}--\ref{thm:main-spins} and Corollary~\ref{cor:inf-vol-first}). Zero-field temperature chaos (Theorem~\ref{thm:main-chaos}) holds on growing cubic windows of every size.}
\label{fig:kac-before-after}
\end{figure}

For the mean-field SK model at zero field and every $\beta > 1$, Lopatto~\cite{Lop26} proved that the Parisi measure $\mu_\beta$ exhibits full replica symmetry breaking with support equal to the whole interval $[0, q_\beta]$; for $\beta > 1$ sufficiently close to $1$, full RSB had been proved earlier by Zhou~\cite{Zho26}. Subsequently, Aronow and Lopatto~\cite{AL26} identified the unperturbed SK overlap array, quenched overlap distributions, and zero-field temperature chaos, and in~\cite{AL7/10} they proved an $O(N^{-7/10})$ bound on the finite-size bias of the zero-field SK free energy for fixed $\beta > 1$. A separate high-dimensional Edwards--Anderson limit $d \to \infty$ is analyzed in~\cite{ALea}.

\begin{table}[t]
\centering
\caption{Summary of results for unperturbed zero-field Gaussian Kac spin glasses at $\beta > 1$ in every spatial dimension $d \ge 1$ (Kac limit $L \gg R^{1+c}$, $R \to \infty$, or $L \to \infty$ first then $R \to \infty$). Here $a(d) = 7d/(7d+10)$ and $0 < c < a(d)/12$.}
\label{tab:summary}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Property ($h=0$, $\beta > 1$) & Previously known & This paper \\
\midrule
Free energy $p_{L,R}(\beta)$ & Converges to $P_\beta$~\cite{FT04}, no rate & $0 \le P_\beta - p_{L,R}(\beta) \le C R^{-a(d)}$ for all $L \ge R$ (Theorem~\ref{thm:main-rate-grad}(a)) \\
\addlinespace[4pt]
Local overlap law & Two-replica annealed law at scale $R$, only with added perturbations~\cite{FT04} & Full multi-replica array on windows of diameter $O(R^{1+c})$ (Theorem~\ref{thm:main-array}) \\
\addlinespace[4pt]
Full RSB, ultrametricity, Poisson--Dirichlet clusters & Open for unperturbed Kac models & Proved unperturbed with $\operatorname{supp}\mu_\beta = [0,q_\beta]$~\cite{Lop26} and exact quenched variance (Theorem~\ref{thm:main-array}) \\
\addlinespace[4pt]
Quenched local spin law and Gibbs-measure limit & Open & Joint convergence to $\mu_{\mathrm{SK}(\beta);[m]}^{\mathrm{quench}}$ and infinite-volume law $\Gamma_{\mathrm{SK}(\beta)}$ (Theorem~\ref{thm:main-spins}) \\
\addlinespace[4pt]
Zero-field temperature chaos & Open & Vanishing $L^2$ cross-temperature overlap on all growing cubic windows (Theorem~\ref{thm:main-chaos}) \\
\bottomrule
\end{tabular}
\end{table}

In this paper we lift the full unperturbed zero-field SK theory to two-spin Kac spin glasses in every spatial dimension $d \ge 1$. We add no perturbing Hamiltonian, and as a spectral assumption we ask only that $\widehat{K} \ge 0$, with no strict spectral lower bound. That class contains every smooth autocorrelation profile $\phi * \tilde{\phi}$, which is a smooth analogue of the radial autocorrelation potentials of~\cite{FT04} (the latter allow non-smooth $\psi$ such as indicator functions, so neither class contains the other), and throughout we work with $p = 2$ and $h = 0$. In Figure~\ref{fig:kac-before-after} and Table~\ref{tab:summary} we compare what was known before with what we prove here.

Our proof rests on a bound that turns the Kac free-energy deficit into a spatial gradient estimate. If we balance the Aronow--Lopatto finite-size bound against box oscillation then we obtain a polynomial rate $R^{-a(d)}$ for our Kac free energy that holds uniformly for all $L \ge R$:
\[
 0 \le P_\beta - p_{L,R}(\beta) \le C R^{-a(d)}, \qquad a(d) = \frac{7d}{7d+10}.
\]
Since the expected pressure is convex in the square-root couplings $\sqrt{J}$ we vary $J$ along the lattice heat semigroup $J_s = e^{s R^2 \Delta} J$, and we control the zero set of $K$ by a Hellinger bound. That variation gives us a polynomial bound on the spatial gradient energy of the smoothed local overlap field, so overlaps are coherent on deterministic regions whose diameter is $W = O(R^{1+c})$ ($0 < c < a(d)/12$). Moving past the range $R$ is what makes the rest work, because on blocks of side $W \gg R$ the inter-block boundary couplings have relative volume $O(R/W) \to 0$. On such blocks we move exponential SK deviation bounds from a decoupled block-SK model over to our Kac model, we identify the full overlap array and quenched local spin laws by cavity deletion, and we prove zero-field local temperature chaos when we pair a two-array cavity argument with a measurable sign reflection on an orthogonal subspace.

\subsection{Model and conventions}\label{subsec:model}

Fix a spatial dimension $d \ge 1$. Here we say that $K \in C_c^\infty(\R^d)$ is an \emph{admissible interaction profile} if $K \ge 0$, $K(-x) = K(x)$, $\operatorname{supp}(K) \subset \{x \in \R^d : |x|_\infty \le r_K\}$, $\int_{\R^d} K(x)\,dx = 1$, and
\begin{equation}\label{eq:K-assumption}
 \widehat{K}(\xi) := \int_{\R^d} K(x) e^{-i\xi\cdot x}\,dx \ge 0
 \qquad \text{for every } \xi \in \R^d.
\end{equation}
Any autocorrelation $K = \phi * \tilde{\phi}$ with $0 \le \phi \in C_c^\infty(\R^d)$, $\tilde{\phi}(x) = \phi(-x)$, and $\int \phi = 1$ is admissible, and $\widehat{K}$ may have real zeros.

For $R \ge 1$ large enough that $Z_R := \sum_{y \in \Z^d} K(y/R) > 0$ we let $J_R(y) := K(y/R)/Z_R$ be the lattice profile on $\Z^d$, and on the $d$-dimensional periodic torus $\Lambda_L := (\Z/L\Z)^d$ of volume $N = L^d$ we let the periodized coupling profile be
\begin{equation}\label{eq:J-def}
 J(x) = J_{R,L}(x) := \sum_{z \in \Z^d} J_R(x + Lz), \qquad x \in \Lambda_L.
\end{equation}
Then $J(x) \ge 0$, $J(-x) = J(x)$, and $\sum_{x \in \Lambda_L} J(x) = 1$ for all $L \ge 1$. Whenever $L > 2 r_K R$ and we identify $\Lambda_L$ with $[-L/2, L/2)^d \cap \Z^d$, we have $J(x) = K(x/R)/Z_R$. We also use $J$ for the convolution operator $(Jv)_x = \sum_{y \in \Lambda_L} J(x-y) v_y$ on $\R^{\Lambda_L}$, and we let $(v, w) := N^{-1}\sum_{x \in \Lambda_L} v_x w_x$ be the normalized inner product.

At inverse temperature $\beta > 0$ and zero external field $h = 0$ we let $(g_{x,y})_{x,y \in \Lambda_L}$ be i.i.d.\ standard Gaussian random variables that are indexed by ordered pairs of sites, and we define the zero-field Gaussian Kac Hamiltonian on $\{-1,1\}^{\Lambda_L}$ by
\begin{equation}\label{eq:ham-def}
 H_{L,R}(\sigma) = H_{L,R,\beta}(\sigma)
 := \beta \sum_{x, y \in \Lambda_L} \sqrt{\frac{J(x-y)}{2}}\, g_{x,y}\,\sigma_x\sigma_y.
\end{equation}
If we set $q_x = q_x(\sigma^1,\sigma^2) := \sigma_x^1 \sigma_x^2$, then its covariance is
\begin{equation}\label{eq:ham-cov}
 \E\big[H_{L,R}(\sigma^1) H_{L,R}(\sigma^2)\big]
 = \frac{\beta^2}{2}\sum_{x,y \in \Lambda_L} J(x-y) q_x q_y
 = \frac{\beta^2}{2} N (q, Jq).
\end{equation}
The Gibbs measure and expected pressure per site are
\begin{align*}
 G_{L,R}(\sigma) &= G_{L,R,\beta}(\sigma) := \frac{e^{H_{L,R}(\sigma)}}{\sum_{\tau \in \{-1,1\}^{\Lambda_L}} e^{H_{L,R}(\tau)}}, \\
 p_{L,R}(\beta) &= p_L(\beta; J) := \frac{1}{N}\,\E \log \sum_{\sigma \in \{-1,1\}^{\Lambda_L}} e^{H_{L,R}(\sigma)}.
\end{align*}
At fixed disorder $g$ we write $\la \cdot \ra = \la \cdot \ra_{L,R}$ for expectation over i.i.d.\ replicas $\sigma^1, \sigma^2, \ldots \sim G_{L,R}$, while we write $\E$ for expectation over $g$.

\begin{remark*}[Equivalence of conventions]
If we drop the diagonal terms $x = y$ from~\eqref{eq:ham-def}, then since $\sigma_x^2 = 1$ we subtract only the configuration-independent centered Gaussian $\beta\sqrt{J(0)/2}\sum_{x\in\Lambda_L} g_{x,x}$. Thus $G_{L,R}$ and $p_{L,R}(\beta)$ do not change, and the off-diagonal sum has the same law as the unordered-pair Hamiltonian $\beta \sum_{\{x,y\},\, x \neq y} \sqrt{J(x-y)}\,\tilde{g}_{xy}\sigma_x\sigma_y$. On the complete graph $J \equiv N^{-1}$ our ordered-pair Hamiltonian has covariance $\frac{\beta^2}{2} N R(\sigma^1,\sigma^2)^2$ with $\xi(q) = \beta^2 q^2/2$ and $\kappa(q) = \xi'(q) = \beta^2 q$, while the unordered-pair SK Hamiltonian of~\cite{AL7/10} has covariance $\frac{\beta^2}{2}(N R(\sigma^1,\sigma^2)^2 - 1)$. Both give the same Gibbs measure, the same finite-volume pressure $p_{N,\beta}$, and the same SK Parisi limit $P_\beta := \lim_{N \to \infty} p_{N,\beta}$~\cite{AL26,AL7/10,Lop26}. Likewise, if we replace $Z_R$ by $R^d$ then we rescale $\beta$ to $\beta\sqrt{Z_R/R^d}$, and by Lemma~\ref{lem:psd} we have $|Z_R/R^d - 1| = O_k(R^{-k})$ for all $k \ge 1$, which shifts the pressure by $O_k(R^{-k})$.
\end{remark*}

For any nonempty subset $D \subset \Lambda_L$, we define the local overlap and infinite-replica local overlap array
\[
 R_D(\sigma^a, \sigma^b) = R_D^{ab} := \frac{1}{|D|}\sum_{x \in D} \sigma_x^a \sigma_x^b,
 \qquad
 R_D := (R_D^{ab})_{1 \le a < b < \infty} \in \Omega := [-1,1]^I,
\]
where $I = \{(a,b) \in \N^2 : a < b\}$ and $\Omega$ carries the compact product topology. We let $\mu_\beta$ be the unique minimizer~\cite{AuC15} of the zero-field SK Parisi functional at inverse temperature $\beta > 1$, and we set $Q = q_\beta := \max\operatorname{supp}\mu_\beta \in (0,1)$. By~\cite[Theorem~1.1]{Lop26}, $\mu_\beta$ takes the form $\mu_\beta(ds) = \rho_\beta(s)\mathbf{1}_{[0,q_\beta)}(s)\,ds + c_\beta \delta_{q_\beta}(ds)$ with $q_\beta, c_\beta \in (0,1)$, $\rho_\beta \ge 0$ smooth, and full support $\operatorname{supp}\mu_\beta = [0, q_\beta]$. As in~\cite[Section~1.2]{AL26}, we let $R^{\mu_\beta, 0} = (\varepsilon_a \varepsilon_b U_{ab})_{a < b}$ be the symmetrized Ruelle probability cascade (RPC) overlap array of $\mu_\beta$, where $\varepsilon_a \in \{-1,1\}$ are i.i.d.\ fair signs independent of the nonnegative RPC array $(U_{ab})_{a<b}$. We let $G_{\mu_\beta}^{\mathrm{RPC}}$ be the random directing measure of $(U_{ab})_{a<b}$ on the sphere $S_Q = \{v \in \ell^2 : \|v\|^2 = Q\}$, and we define the symmetrized directing measure
\[
 G := \frac{1}{2}\big(G_{\mu_\beta}^{\mathrm{RPC}} + (-\mathrm{id})_\# G_{\mu_\beta}^{\mathrm{RPC}}\big)
\]
on $S_Q$, so that i.i.d.\ draws from $G$ have signed overlap array $R^{\mu_\beta, 0}$. We write $Q_{\mathrm{SK}(\beta),0}^{\mathrm{RPC}} \in \cP(\Omega)$ for the quenched overlap-array law $G^{\otimes \infty} \circ (v^a \cdot v^b)_{a<b}^{-1}$.

\subsection{Main results}\label{subsec:results}

We set
\[
 a(d) := \frac{7d}{7d + 10} \ge \frac{7}{17}.
\]
We write $\Delta$ for the lattice Laplacian $(\Delta f)(x) = \sum_{j=1}^d (f(x+e_j) + f(x-e_j) - 2f(x))$, $A := R^2 \Delta$, and $F := J^{1/2} q$, where $J^{1/2}$ is the positive semidefinite square root of $J$.

\begin{theorem}[Quantitative Kac free energy and spatial overlap gradient bound]\label{thm:main-rate-grad}
Fix $d \ge 1$, $\beta > 1$, and an admissible interaction profile $K \in C_c^\infty(\R^d)$ as in Section~\ref{subsec:model}. There are constants $C = C(\beta, d, K) < \infty$ and $R_1 = R_1(d, K) \ge 1$ such that for all $R \ge R_1$ and all $L \ge R$:
\begin{enumerate}
\item[(a)] The finite-volume Kac pressure obeys the two-sided polynomial bound
\begin{equation}\label{eq:main-rate}
 0 \le P_\beta - p_{L,R}(\beta) \le C R^{-a(d)}, \qquad a(d) = \frac{7d}{7d+10}.
\end{equation}
\item[(b)] The spatial gradient energy of the smoothed two-replica overlap field $F = J^{1/2} q$ satisfies
\begin{equation}\label{eq:main-grad}
 \mathcal{E}_R := \E\la (F, -AF) \ra_{L,R}
 = R^2 \sum_{j=1}^d \E\la |F(e_j) - F(0)|^2 \ra_{L,R}
 \le C R^{-a(d)/6}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Super-range synchronization, full Parisi RSB, ultrametricity, and quenched overlap laws]\label{thm:main-array}
Fix $d \ge 1$, $\beta > 1$, an admissible interaction profile $K \in C_c^\infty(\R^d)$, and any exponent $0 < c < a(d)/12$ (in particular, $c = 1/100$ works in every dimension $d \ge 1$). Along any sequence $(L_n, R_n)$ with $R_n \to \infty$ and $L_n / R_n^{1+c} \to \infty$, let $C_n^{(1)},\ldots,C_n^{(p)} \subset \Lambda_{L_n}$ be a fixed finite family of deterministic growing cubic windows with $\operatorname{side}(C_n^{(j)}) \to \infty$ and joint diameter $O(R_n^{1+c})$. Then:
\begin{enumerate}
\item[(a)] \emph{(Annealed joint array synchronization, ultrametricity, and full RSB.)} The joint multi-window overlap array $\big(R_{C_n^{(1)}},\ldots,R_{C_n^{(p)}}\big)$ converges weakly on $\Omega^p$ to the diagonal copy $\big(R^{\mu_\beta, 0},\ldots,R^{\mu_\beta, 0}\big)$ of the zero-field SK Parisi cascade array. In particular, the limiting array obeys the full Ghirlanda--Guerra identities~\cite[Theorem~1.1]{AL26} for $|R_{1,n+1}|$ given $(R_{ij})_{1 \le i < j \le n}$, ultrametricity $|R_{12}| \ge \min(|R_{13}|, |R_{23}|)$ almost surely~\cite[Corollary~1.4]{AL26}, Poisson--Dirichlet $\mathrm{PD}(\mu_\beta([0,q]), 0)$ cluster frequencies for clusters of $|R_{ij}| > q$ at any $0 < q < Q$~\cite[Corollary~1.5]{AL26} with a single cluster at $q = 0$, and full replica symmetry breaking support $\operatorname{supp}\mu_\beta = [0, q_\beta]$~\cite{Lop26}.
\item[(b)] \emph{(Quenched overlap-array law and non-self-averaging.)} The random quenched joint overlap-array distribution
\[
 Q_{n; C^{(1)},\ldots,C^{(p)}}^g := G_{L_n, R_n}^{\otimes \infty} \circ \big(R_{C_n^{(1)}},\ldots,R_{C_n^{(p)}}\big)^{-1} \in \cP(\Omega^p)
\]
converges in distribution to $\mathrm{diag}_\# Q_{\mathrm{SK}(\beta),0}^{\mathrm{RPC}}$ in $\cP(\Omega^p)$. Moreover, for $C_n = C_n^{(1)}$ and any bounded Borel function $\psi : [0,1] \to \R$ whose discontinuity set has $\mu_\beta$-measure zero,
\begin{equation}\label{eq:main-var}
 \lim_{n \to \infty} \operatorname{Var}_g\big(\la \psi(|R_{C_n}^{12}|) \ra_{L_n, R_n}\big)
 = \frac{1}{3}\operatorname{Var}_{\mu_\beta}(\psi).
\end{equation}
Since $\mu_\beta$ is non-degenerate for $\beta > 1$, the quenched local overlap law $G_{L_n, R_n}^{\otimes 2} \circ |R_{C_n}^{12}|^{-1}$ does not converge weakly in probability to any deterministic measure.
\end{enumerate}
\end{theorem}

For the limiting quenched spin law, given the symmetrized directing measure $G$ we let $(Y^{(x)})_{x \in \Z^d}$ be independent copies of the centered Gaussian process on $S_Q$ whose covariance is $\E[Y^{(x)}(v) Y^{(x)}(w) \mid G] = \beta^2 (v \cdot w)$. For any finite set $A = \{x_1,\ldots,x_m\} \subset \Z^d$ of $m$ distinct sites we put $Z_A := \int_{S_Q} \prod_{r=1}^m \cosh(Y^{(x_r)}(w))\, G(dw)$, and we let the random probability measure $\mu_{\mathrm{SK}(\beta); A}^{\mathrm{quench}} \in \cP(\{-1,1\}^A)$ and cavity-reweighted directing measure $\widehat{G}_A$ be
\begin{equation}\label{eq:main-spin-law}
\begin{aligned}
 \mu_{\mathrm{SK}(\beta); A}^{\mathrm{quench}}(e)
 &:= \frac{1}{Z_A}\int_{S_Q} \prod_{r=1}^m \frac{1}{2} e^{e_r Y^{(x_r)}(v)}\, G(dv),
 \\[1ex]
 \widehat{G}_A(dv)
 &:= \frac{1}{Z_A}\prod_{r=1}^m \cosh(Y^{(x_r)}(v))\, G(dv),
\end{aligned}
\end{equation}
while we let $\widehat{Q}_A^{\mathrm{RPC}} := \widehat{G}_A^{\otimes \infty} \circ (v^a \cdot v^b)_{a < b}^{-1} \in \cP(\Omega)$ be its quenched overlap-array law. Since the SK directing measure is cavity-invariant up to isometry~\cite[Corollary~1.6]{AL26}, if we marginalize~\eqref{eq:main-spin-law} over any site $x_m \in A$ then we recover the same formula with $\mathcal{C}_{\beta,0}(G) \stackrel{d}{=} G$ in place of $G$, while the other fields $(Y^{(x_r)})_{r<m}$ are still conditionally Gaussian and independent of the first tilt. Hence if we pick an exhausting chain $A_1 \subset A_2 \subset \cdots$ of finite subsets of $\Z^d$, then the laws of $\mu_{\mathrm{SK}(\beta); A_k}^{\mathrm{quench}}$ are consistent as we marginalize. Since each $\cP(\{-1,1\}^{A_k})$ is compact and metrizable, Kolmogorov's extension theorem gives us a unique law of a random infinite-volume probability measure $\Gamma_{\mathrm{SK}(\beta)} \in \cP(\{-1,1\}^{\Z^d})$ whose marginal on any finite $A \subset \Z^d$ has the law~\eqref{eq:main-spin-law}.

\begin{theorem}[Limiting quenched local spin distributions and infinite-volume Gibbs law]\label{thm:main-spins}
Under the hypotheses of Theorem~\ref{thm:main-array}, let $A_n = \{x_{n,1},\ldots,x_{n,m}\} \subset \Lambda_{L_n}$ be any deterministic sequence of ordered lists of $m$ distinct sites ($m \ge 1$ fixed), and let $C_n \subset \Lambda_{L_n}$ be any deterministic growing cubic window such that $A_n \cup C_n$ has diameter $O(R_n^{1+c})$. Then:
\begin{enumerate}
\item[(a)] The pair $\big(G_{L_n, R_n}|_{A_n},\, Q_{n; C_n}^g\big)$ converges in distribution on $\cP(\{-1,1\}^m) \times \cP(\Omega)$ to the pair $\big(\mu_{\mathrm{SK}(\beta); [m]}^{\mathrm{quench}},\, \widehat{Q}_{[m]}^{\mathrm{RPC}}\big)$, uniformly over all $m$-element subsets $A_n$ in a cube of side $O(R_n^{1+c})$.
\item[(b)] If we view $G_{L_n, R_n}$ as a random probability measure on $\{-1,1\}^{\Z^d}$ via periodic extension from $[-L_n/2, L_n/2)^d$, then $G_{L_n, R_n}$ converges in distribution to $\Gamma_{\mathrm{SK}(\beta)}$ in the weak topology on $\cP(\{-1,1\}^{\Z^d})$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-field local temperature chaos]\label{thm:main-chaos}
Fix $d \ge 1$, distinct inverse temperatures $\beta_1, \beta_2 > 1$, an admissible interaction profile $K \in C_c^\infty(\R^d)$, and $0 < c < a(d)/12$. Couple $G_{L,R,\beta_1}$ and $G_{L,R,\beta_2}$ through the same Gaussian disorder $g$, and let $(\sigma, \tau) \sim G_{L,R,\beta_1} \otimes G_{L,R,\beta_2}$ conditionally on $g$. Along any sequence $(L_n, R_n)$ with $R_n \to \infty$ and $L_n / R_n^{1+c} \to \infty$, and for any sequence of deterministic growing cubic windows $C_n \subset \Lambda_{L_n}$ of arbitrary growing side $s_n \to \infty$ ($s_n \le L_n$),
\begin{equation}\label{eq:main-chaos}
 \lim_{n \to \infty} \E\big\la R_{C_n}(\sigma, \tau)^2 \big\ra_{L_n, R_n} = 0.
\end{equation}
\end{theorem}

\begin{corollary}[Infinite-volume-first limit]\label{cor:inf-vol-first}
Fix $d \ge 1$, an admissible interaction profile $K \in C_c^\infty(\R^d)$, and $0 < c < a(d)/12$. For each $R \ge 1$ and $\beta > 1$ (or distinct $\beta_1, \beta_2 > 1$), let $\Gamma_R \in \cP(\{-1,1\}^{\Z^d})$ (or $(\Gamma_R^{(\beta_1)}, \Gamma_R^{(\beta_2)})$) be any subsequential limit in distribution, jointly with the disorder, of the random periodic-torus Gibbs measures $G_{L,R,\beta}$ (or $(G_{L,R,\beta_1}, G_{L,R,\beta_2})$ with common disorder $g$) along deterministic $L \to \infty$ at fixed $R$. In particular, this includes any random infinite-volume Gibbs state sampled from a subsequential Aizenman--Wehr metastate~\cite{AW90}. As $R \to \infty$, Theorems~\ref{thm:main-array}, \ref{thm:main-spins}, and~\ref{thm:main-chaos} hold verbatim with $G_{L_n, R_n}$ replaced by $\Gamma_R$ (or $(\Gamma_R^{(\beta_1)}, \Gamma_R^{(\beta_2)})$), where the variance in~\eqref{eq:main-var} is over the law of the random state $\Gamma_R$ and in Theorem~\ref{thm:main-chaos} the growing cubic windows $C_R \subset \Z^d$ may have arbitrary growing side $s_R \to \infty$.
\end{corollary}

In Section~\ref{sec:quant-ft} we prove Theorem~\ref{thm:main-rate-grad}(a) and check that our rate is uniform under heat-semigroup smoothing, and in Section~\ref{sec:diffusion} we derive the gradient energy bound of Theorem~\ref{thm:main-rate-grad}(b) and super-range synchronization while we place the routine kernel and transfer proofs in Appendix~\ref{app:kernel}. In Section~\ref{sec:array-cavity} we prove macroblock deviation suppression, the energy identity, and Theorem~\ref{thm:main-array}. Next we prove Theorem~\ref{thm:main-spins} and Corollary~\ref{cor:inf-vol-first} in Section~\ref{sec:quenched-spins}, we prove Theorem~\ref{thm:main-chaos} in Section~\ref{sec:temperature} (with auxiliary cavity checks in Appendix~\ref{app:two-temp}), and we close with open problems in Section~\ref{sec:discussion}. In Appendix~\ref{app:sphere} we state and prove general forms of~\cite[Propositions~5.4--5.6 and~6.1]{AL26}, which restrict the directing measure to a sphere and identify the overlap law there, and which we use for the Kac limits.

\section{Quantitative two-sided free energy bounds}\label{sec:quant-ft}

Here we prove Theorem~\ref{thm:main-rate-grad}(a) for a general kernel $J$ so that we can apply it straight to the heat-smoothed kernels of Section~\ref{sec:diffusion}. We call $J : \Lambda \to [0,\infty)$ a \emph{coupling profile} on $\Lambda = \Lambda_L = (\Z/L\Z)^d$ ($N = L^d$) if
\begin{equation}\label{eq:J-stoch}
 J(-x) = J(x), \qquad \sum_{x \in \Lambda} J(x) = 1.
\end{equation}
We use the ordered-pair Hamiltonian $H_J(\sigma) = \beta \sum_{x,y \in \Lambda} \sqrt{J(x-y)/2}\, g_{x,y}\sigma_x\sigma_y$ of~\eqref{eq:ham-def}. Its covariance is $C_J(\sigma^1,\sigma^2) = \frac{\beta^2}{2} N (q, Jq)$ and its pressure is $p_L(\beta; J) = N^{-1}\E\log\sum_\sigma e^{H_J(\sigma)}$. We need two mean-field bounds for the zero-field SK pressure $p_{N,\beta}$ (where $J \equiv N^{-1}$):
\begin{itemize}
\item Guerra's upper bound~\cite{Guerra03} (restated in~\cite[Section~1.2]{AL7/10}) states that $p_{N,\beta} \le P_\beta$ for all $N \ge 1$ and $\beta > 0$.
\item The Aronow--Lopatto finite-size bound~\cite[Theorem~1.1]{AL7/10} states that for any $\beta > 1$ there is $C_\beta < \infty$ such that $P_\beta - p_{N,\beta} \le C_\beta N^{-7/10}$ for all $N \ge 2$.
\end{itemize}

\begin{lemma}[Torus positivity via Poisson summation]\label{lem:psd}
For any admissible interaction profile $K \in C_c^\infty(\R^d)$, the periodized lattice profile $J = J_{R,L}$ of~\eqref{eq:J-def} satisfies $Z_R = R^d(1 + O_k(R^{-k}))$ for all $k \ge 1$, and its circulant matrix $[J(x-y)]_{x,y \in \Lambda_L}$ is positive semidefinite with eigenvalues $0 \le \widehat{J}(\theta) \le 1$ for all $L \ge 1$ and all $R \ge R_0(K)$.
\end{lemma}

\begin{proof}
For any torus frequency $\theta \in (2\pi/L)\Z^d \cap [-\pi,\pi)^d$, we write
\[
 Z_R \widehat{J}(\theta)
 = Z_R \sum_{x \in \Lambda_L} J_{R,L}(x) e^{-i\theta\cdot x}
 = \sum_{y \in \Z^d} K(y/R) e^{-i\theta\cdot y}
 = R^d \sum_{m \in \Z^d} \widehat{K}\big(R(\theta + 2\pi m)\big).
\]
Here the last equality holds pointwise by the Poisson summation formula because $K \in C_c^\infty(\R^d)$ implies $\widehat{K} \in \mathcal{S}(\R^d)$. If we set $\theta = 0$, then the rapid decay of $\widehat{K}$ and $\widehat{K}(0) = 1$ yield $Z_R = R^d(1 + O_k(R^{-k}))$. Since $\widehat{K} \ge 0$ everywhere, we have $\widehat{J}(\theta) \ge 0$, and we also have $\widehat{J}(\theta) \le \sum_{x \in \Lambda_L} J(x) = 1$.
\end{proof}

We repeatedly use the standard Gaussian interpolation identity~\cite{Pan13,Tal11}. Let $X$ and $Y$ be independent centered Gaussian processes on a finite set $\Sigma$ with covariances $C_X$ and $C_Y$, and let $\varphi(t) = N^{-1}\E\log\sum_{\sigma\in\Sigma} \exp(\sqrt{t}\,X_\sigma + \sqrt{1-t}\,Y_\sigma)$. Then
\begin{equation}\label{eq:gauss-interp}
 \varphi'(t) = \frac{1}{2N}\,\E\big\la \Delta(\sigma,\sigma) - \Delta(\sigma^1,\sigma^2)\big\ra_t,
 \qquad \Delta := C_X - C_Y.
\end{equation}
To verify~\eqref{eq:gauss-interp}, we differentiate under the expectation to obtain $\varphi'(t) = \frac{1}{2N}\E\la t^{-1/2} X_\sigma - (1-t)^{-1/2} Y_\sigma \ra_t$ and apply Gaussian integration by parts in $X$ and $Y$.

\begin{proposition}[Exact SK upper comparison]\label{prop:upper}
Let $J$ satisfy~\eqref{eq:J-stoch} and be positive semidefinite on $\Lambda_L$. Then $p_L(\beta; J) \le p_{N,\beta} \le P_\beta$ for all $\beta > 0$ and all $L \ge 1$.
\end{proposition}

\begin{proof}
We let $\Pi_0$ be the orthogonal projection onto constant functions on $\Lambda_L$, with matrix entries $N^{-1}$. Since $J$ is symmetric, positive semidefinite, and stochastic, it fixes constant vectors and has all remaining eigenvalues in $[0,1]$, so $J - \Pi_0$ is positive semidefinite. Let $H_{\mathrm{SK}}$ be an independent ordered-pair SK Hamiltonian on $\Lambda_L$, with covariance $C_{\mathrm{SK}}(\sigma^1,\sigma^2) = \frac{\beta^2}{2} N (q, \Pi_0 q)$. When we apply~\eqref{eq:gauss-interp} to $X = H_J$ and $Y = H_{\mathrm{SK}}$, we find $\Delta(\sigma,\sigma) = 0$ and $\Delta(\sigma^1,\sigma^2) = \frac{\beta^2}{2} N (q, (J - \Pi_0)q)$. Thus
\[
 \varphi'(t) = -\frac{\beta^2}{4}\,\E\big\la (q, (J - \Pi_0)q) \big\ra_t \le 0,
\]
and therefore $p_L(\beta; J) = \varphi(1) \le \varphi(0) = p_{N,\beta} \le P_\beta$ by Guerra's bound~\cite{Guerra03}.
\end{proof}

\begin{definition}[Box-oscillation sum]\label{def:osc}
For $\rho \ge 0$ and $J : \Lambda_L \to \R$, we set
\[
 \mathrm{Osc}_\rho J(y) := \sup_{|z|_\infty \le \rho} |J(y+z) - J(y)|,
 \qquad
 \omega_\rho(J) := \sum_{y \in \Lambda_L} \mathrm{Osc}_\rho J(y).
\]
\end{definition}

\begin{proposition}[Quantitative Franz--Toninelli lower bound]\label{prop:lower}
Let $J$ satisfy~\eqref{eq:J-stoch} (positive semidefiniteness is not needed), let $\beta > 1$, and let $\ell \ge 2$ be an integer with $\ell \le L$. Then
\begin{equation}\label{eq:prop-lower}
 P_\beta - p_L(\beta; J) \le C_\beta\,\ell^{-7d/10} + \frac{\beta^2}{4}\,\omega_{4\ell}(J),
\end{equation}
where $C_\beta$ is the constant in~\cite[Theorem~1.1]{AL7/10}.
\end{proposition}

\begin{lemma}[Oscillation of the Kac profile]\label{lem:osc}
Set $\omega_\rho(J_R) := \sum_{y \in \Z^d} \sup_{|z|_\infty \le \rho} |J_R(y+z) - J_R(y)|$. For $K \in C_c^\infty(\R^d)$ supported in $\{|x|_\infty \le r_K\}$ with Lipschitz constant $\mathrm{Lip}(K)$ for $|\cdot|_\infty$, and for all $R \ge R_0(K)$ such that $Z_R \ge \frac{1}{2} R^d$, every $1 \le \rho \le R$ and every $L \ge 1$ satisfy
\[
 \omega_\rho(J_{R,L}) \le \omega_\rho(J_R) \le 2(2r_K + 3)^d\,\mathrm{Lip}(K)\,\frac{\rho}{R}.
\]
\end{lemma}

We prove Proposition~\ref{prop:lower} (via box partitioning, Gaussian interpolation against a block-SK Hamiltonian, and a weighted Schur test) and Lemma~\ref{lem:osc} in Appendix~\ref{app:kernel}.

\begin{proof}[Proof of Theorem~\ref{thm:main-rate-grad}(a)]
We obtain the lower inequality $P_\beta - p_{L,R}(\beta) \ge 0$ from Proposition~\ref{prop:upper} and Lemma~\ref{lem:psd}. For the upper bound, we set $\ell := \lceil R^{10/(10+7d)} \rceil$. Whenever $R \ge R_1(d, K)$, we have $2 \le \ell \le R/4 \le L$. Applying Proposition~\ref{prop:lower} and Lemma~\ref{lem:osc} with $\rho = 4\ell$, we obtain
\[
 P_\beta - p_{L,R}(\beta)
 \le C_\beta \ell^{-7d/10} + 2\beta^2 (2r_K+3)^d\,\mathrm{Lip}(K)\,\frac{\ell}{R}
 \le C(\beta, d, K)\, R^{-7d/(7d+10)}. \qedhere
\]
\end{proof}

\begin{remark}[Heat-smoothed kernels and all $\beta > 0$]\label{rem:heat-unif}
If $J$ satisfies~\eqref{eq:J-stoch} and is positive semidefinite, then so is $J_s = e^{s R^2 \Delta} J$ for all $s \ge 0$, because the lattice heat semigroup preserves nonnegativity and unit row sums while multiplying Fourier modes by $e^{-s R^2 \sum_j 4\sin^2(\theta_j/2)} \in (0,1]$. Hence Proposition~\ref{prop:upper} implies $p_L(\beta; J_s) \le P_\beta$ for all $s \ge 0$, and pointwise positivity of the heat kernel implies $\omega_\rho(J_s) \le \omega_\rho(J)$. For $J = J_{R,L}$ and $J_s = e^{s R^2 \Delta} J_{R,L}$, Theorem~\ref{thm:main-rate-grad}(a) therefore holds uniformly in $s \ge 0$. For $0 < \beta \le 1$, if we replace~\cite[Theorem~1.1]{AL7/10} by the $O(\beta N^{-1/2})$ bound of~\cite[Theorem~1.1, (1.5)]{AL1/2}, we obtain $0 \le P_\beta - p_{L,R}(\beta) \le C R^{-d/(d+2)}$.
\end{remark}

\section{Heat-semigroup diffusion and spatial synchronization}\label{sec:diffusion}

Throughout this section we fix $d \ge 1$, $\beta > 1$, an admissible interaction profile $K \in C_c^\infty(\R^d)$, and $a = a(d) = 7d/(7d+10)$. We let $B$ denote the orthogonal projection that averages on each block of a partition of $\Lambda_L$ into rectangular blocks. For blocks of minimum side $m_0 \gg R$ and any vector $q$ with $|q_x| \le 1$,
\begin{equation}\label{eq:kac-large}
 (q, Jq) \ge (q, Bq) - C R/m_0.
\end{equation}
Indeed, positive semidefiniteness of $J$ implies $(q - Bq, J(q - Bq)) \ge 0$, so $(q, Jq) \ge 2(JBq, q) - (Bq, JBq)$. Since $JBq$ agrees with $Bq$ outside a boundary strip of relative volume $O(R/m_0)$ and $(Bq, JBq) \le (Bq, Bq) = (q, Bq)$ because $0 \le \widehat{J} \le 1$, we obtain~\eqref{eq:kac-large}.

\subsection{A variation at a kernel with zeros}\label{subsec:hellinger}

On $\Z^d$ we let $\Delta_{\Z^d}$ be the lattice Laplacian, we set $A_{\Z^d} := R^2 \Delta_{\Z^d}$, and for $s > 0$ we put $J_{R, s} := e^{s A_{\Z^d}} J_R$; on $\Lambda_L$ we likewise set $A := R^2 \Delta$ and $J_s := e^{s A} J$. Since $K$ is smooth and compactly supported, for all $R \ge R_0(K)$ we have $\|A_{\Z^d} J_R\|_{\ell^1(\Z^d)} + \|A_{\Z^d}^2 J_R\|_{\ell^1(\Z^d)} \le C$ and $\|A_{\Z^d} J_R\|_{\ell^\infty(\Z^d)} \le C R^{-d}$. Since $e^{t A_{\Z^d}}$ contracts both $\ell^1(\Z^d)$ and $\ell^\infty(\Z^d)$, if we integrate the first and second derivatives in $s$ then we get
\begin{equation}\label{eq:heat-rem-Zd}
 \|J_{R,s} - J_R - s A_{\Z^d} J_R\|_{\ell^1(\Z^d)} \le C s^2, \qquad \|J_{R,s} - J_R\|_{\ell^\infty(\Z^d)} \le C s R^{-d}.
\end{equation}
For periodization from $\ell^1(\Z^d)$ to $\ell^1(\Lambda_L)$ we write $\Pi_L f(x) := \sum_{z \in \Z^d} f(x + Lz)$ ($x \in \Lambda_L$). Because $\Pi_L$ is an $\ell^1$-contraction and satisfies $\Pi_L \Delta_{\Z^d} = \Delta \Pi_L$, the exponential series gives $\Pi_L J_{R,s} = J_s$ and $\Pi_L(A_{\Z^d} J_R) = A J$ for all $L \ge 1$. Hence~\eqref{eq:heat-rem-Zd} contracts to the torus:
\begin{equation}\label{eq:heat-rem}
 \|J_s - J - sAJ\|_{\ell^1(\Lambda_L)} \le C s^2
 \qquad \text{for every } L \ge 1.
\end{equation}

\begin{lemma}[Hellinger estimate across zeros]\label{lem:kac-hellinger}
For $0 < s, u < 1$, all sufficiently large $R \ge R_1(d, K)$, and all $L \ge 1$,
\begin{equation}\label{eq:kac-hellinger}
 \sum_{z \in \Lambda_L} \big(\sqrt{J_s(z)} - \sqrt{J(z)}\big)^2
 \le \sum_{y \in \Z^d} \big(\sqrt{J_{R,s}(y)} - \sqrt{J_R(y)}\big)^2
 \le C\Big(\frac{s^2}{u} + s\big(u^{1/4} + R^{-1} u^{-1/4}\big) + s^2\Big).
\end{equation}
\end{lemma}

In Appendix~\ref{app:kernel} we prove Lemma~\ref{lem:kac-hellinger}: we split $\Z^d$ at the level $K(y/R) = u$ and we bound the second differences near the zero set of $K$ using Glaeser's inequality $|f'|^2 \le 2 M f$.

\subsection{Gradient energy and spatial synchronization}\label{subsec:sync}

\begin{proof}[Proof of Theorem~\ref{thm:main-rate-grad}(b)]
At fixed Gaussian disorder $(g_{x,y})$ the log partition function is convex in the vector of ordered-pair weights $c_{x,y} = \sqrt{J(x-y)}$, so the expected pressure is convex in $c$ as well. At $\sqrt{J}$ we evaluate its supporting-plane inequality against $\sqrt{J_s}$, which needs only pointwise square roots and remains valid even where $J$ vanishes. By Gaussian integration by parts we find that the partial derivative with respect to $c_{x,y}$ at $\sqrt{J}$ is $\frac{\beta^2}{2N}\sqrt{J(x-y)}(1 - \E\la q_x q_y \ra)$. After we take $\E$ we use translation invariance and plug in the identity $2\sqrt{J(z)}(\sqrt{J_s(z)} - \sqrt{J(z)}) = J_s(z) - J(z) - (\sqrt{J_s(z)} - \sqrt{J(z)})^2$ so that
\[
 p_L(\beta; J_s) - p_L(\beta; J)
 \ge \frac{\beta^2}{4}\sum_{z \in \Lambda_L}
     \Big[J_s(z) - J(z) - \big(\sqrt{J_s(z)} - \sqrt{J(z)}\big)^2\Big]
     \big(1 - \E\la q_0 q_z \ra\big).
\]
Now we let $F := J^{1/2} q$. Since $A$ commutes with $J^{1/2}$ and $\sum_z (AJ)(z) = 0$, the linear term $s AJ$ in $J_s - J$ contributes $\frac{\beta^2 s}{4}\mathcal{E}_R$, where $\mathcal{E}_R = \E\la (F, -AF) \ra = R^2\sum_{j=1}^d \E\la |F(e_j) - F(0)|^2 \ra$. By Proposition~\ref{prop:upper} and Remark~\ref{rem:heat-unif} we have $p_L(\beta; J_s) \le P_\beta$, whereas Theorem~\ref{thm:main-rate-grad}(a) gives $P_\beta - p_L(\beta; J) \le C R^{-a}$ for all $L \ge R$. When we combine our two bounds with~\eqref{eq:heat-rem} and Lemma~\ref{lem:kac-hellinger} and we pick $s = R^{-5a/6}$ and $u = R^{-2a/3}$, we obtain
\begin{equation}\label{eq:kac-gradient}
 \mathcal{E}_R \le C\Big(\frac{R^{-a}}{s} + \frac{s}{u} + u^{1/4} + R^{-1} u^{-1/4} + s\Big)
 \le C' R^{-a/6},
\end{equation}
which holds uniformly for all $R \ge R_1(d, K)$ and all $L \ge R$.
\end{proof}

From now on we fix $0 < c < a(d)/12$ and work along sequences where $R \to \infty$ and $L/R^{1+c} \to \infty$.

\begin{proposition}[Super-range overlap synchronization without spectral lower bounds]\label{prop:kac-sync}
Fix $0 < c < a(d)/12$. Along any sequence with $R \to \infty$ and $L/R^{1+c} \to \infty$, averages of $q$ on rectangular blocks of sides comparable to $R^{1+c}$, and values of $Jq$ at points in the same region of diameter $O(R^{1+c})$, agree up to errors tending to zero in mean square uniformly in their locations. For a partition into such blocks, $(q, Jq) - (q, Bq)$ tends to zero in mean absolute value.
\end{proposition}

\begin{proof}
Since $J^{1/2}$ is an $\ell^2(\Lambda_L)$-contraction that commutes with translations, we see that~\eqref{eq:kac-gradient} also holds if we replace $F$ by $Jq = J^{1/2} F$. When we telescope along a shortest lattice path of length $l$ and use translation invariance, we get
\[
 \E\la |(Jq)_x - (Jq)_y|^2 \ra \le C (l/R)^2 R^{-a/6}.
\]
When $l = O(R^{1+c})$ the right-hand side is $O(R^{2c - a/6}) = o(1)$ uniformly in $x$, $y$, and $L$. On any rectangular block $D$ whose sides are comparable to $R^{1+c}$, the averages of $q$ and $Jq$ differ deterministically by $O(R^{-c})$ since $J$ has support radius $r_K R$ and crosses the boundary only inside a strip of relative volume $O(R^{-c})$. By Jensen's inequality we get the first claim. For the second we write $(q, Jq) - (q, Bq) = N^{-1}\sum_{x\in\Lambda_L} q_x((Jq)_x - (Bq)_x)$; since the first claim holds on each block, we have $\E\la |(q, Jq) - (q, Bq)| \ra \to 0$.
\end{proof}

\begin{lemma}[Local two-site permutation estimate]\label{lem:kac-swap}
Inside a cube of side $\lfloor \epsilon R \rfloor$ with $0 < \epsilon < 1$, the average of any bounded single-site function of finitely many replicas (possibly at different fixed temperatures) on any growing subcube differs from its average on the whole cube by $O(\epsilon) + o(1)$ in expected squared difference.
\end{lemma}

In Appendix~\ref{app:kernel} we prove Lemma~\ref{lem:kac-swap}: we interpolate bond variances under a two-site transposition and we bound the third cumulant that comes out.

\subsection{Single-temperature spin averages on smaller windows}\label{subsec:mono}

For a fixed number $n$ of replicas at one temperature $\beta > 1$ we let $\varphi_x = f(\sigma_x^1,\ldots,\sigma_x^n)$ with $|f| \le 1$, and we write $\varphi_D := |D|^{-1}\sum_{x \in D} \varphi_x$.

\begin{proposition}[Synchronization of arbitrary single-temperature local monomials]\label{prop:kac-mono}
Fix $0 < c < a(d)/12$. Along any sequence with $R \to \infty$ and $L/R^{1+c} \to \infty$, for any two deterministic growing cubic windows $C, C' \subset \Lambda_L$ of joint diameter $O(R^{1+c})$, we have $\E\la |\varphi_C - \varphi_{C'}|^2 \ra \to 0$.
\end{proposition}

In Appendix~\ref{app:kernel} we prove Proposition~\ref{prop:kac-mono}. Under our decoupled block-SK model $H_B$ permutation invariance and Azuma's inequality give an exponential bound on bad tiles; we then transfer that bound to $H_J$ via the constrained interpolation of Lemma~\ref{lem:macro-dev} (whose proof is independent of Proposition~\ref{prop:kac-mono}, so there is no circularity), and we treat sub-range windows via Lemma~\ref{lem:kac-swap}.

\begin{corollary}\label{cor:kac-all}
For any finite collection of deterministic growing cubic windows of joint diameter $O(R^{1+c})$, the averages of $q$ on these windows and the values of $Jq$ at points in this region differ by quantities tending to zero in mean square, uniformly in their locations within the region.
\end{corollary}

\begin{proof}
In Proposition~\ref{prop:kac-mono} we put $f(\sigma^1,\sigma^2) = \sigma^1\sigma^2$ so that we compare every window to a common cube of side $\lfloor A_0 R^{1+c}\rfloor$, and we then apply Proposition~\ref{prop:kac-sync}.
\end{proof}

\section{Macroblock deviation bounds and one-temperature array identification}\label{sec:array-cavity}

Throughout this section we fix $d \ge 1$, $\beta > 1$, $h = 0$, $0 < c < a(d)/12$, and a constant $A_0 > 0$, and we work along sequences $(L, R)$ with $R \to \infty$ and $L/R^{1+c} \to \infty$. We set $W = \lfloor A_0 R^{1+c}\rfloor$, so eventually $L \ge 2W$. We partition each axis of $\Lambda_L$ into consecutive intervals of length $W$ with the remainder merged into the last interval, obtaining blocks $\cB$ whose sides lie in $[W, 2W)$, regular $W$-cubes $\cB_{\mathrm{reg}}$ (irregular blocks have total volume $O(NW/L) = o(N)$), and block-averaging projection $B$. We let $D_0 = \{0,\ldots,W-1\}^d \in \cB_{\mathrm{reg}}$ be the canonical regular macroblock.

\subsection{Macroblock deviation suppression and energy identity}\label{subsec:macro-dev}

We recall the one-group and two-group constructions of~\cite[Section~3.1]{AL26} for $\xi(q) = \beta^2 q^2/2$ and $h = 0$, which pin down the conditional spin moments of cavity replicas from their overlap matrix. In the one-group case we take $\ell = k \ge 1$ replicas and overlap matrix $M$ with $M_{aa} = 1$ and $M_{ab} = S \in [0,1]$ for $a \neq b$. In the two-group case we take $\ell = 2k$ replicas indexed by $(g, j) \in \{1,2\} \times \{1,\ldots,k\}$ and $M$ with $M_{aa} = 1$, within-group overlap $S \in [0,1]$, and between-group overlap $r \in [-S, S]$. For any monomial $P_0(\epsilon^1,\ldots,\epsilon^\ell) \in \{-1,1\}$ of the construction, we let $c_* = c(P_0; S)$ or $c(P_0; r, S)$ be the scalar Parisi coefficient of~\cite[Lemma~3.2]{AL26}. Explicitly, let $(u,X)$ be the scalar pair of Section~\ref{subsec:sph-setting} for $t_* = \beta^2$ and for $\rho$ the image of $\mu_\beta$ under $q \mapsto \beta^2 q$. If $P_0$ is a product of $n_1$ spins of one group, then $c(P_0;S) = \E[u(\beta^2 S,X_{\beta^2 S})^{n_1}]$. If $P_0$ is a product of $n_1$ spins of the first and $n_2$ spins of the second group, then $c(P_0;r,S) = \E[u(\beta^2 S,X^1_{\beta^2 S})^{n_1}u(\beta^2 S,X^2_{\beta^2 S})^{n_2}]$ for $r \ge 0$, where $X^1, X^2$ are copies of $X$ that agree up to time $\beta^2 r$ and are conditionally independent afterwards, and $c(P_0;r,S) = (-1)^{n_2}c(P_0;|r|,S)$ for $r < 0$. For any block $D \in \cB$ and $\eta, \delta > 0$, we define (with $\max_\emptyset := 0$ when $\ell = 1$, so the overlap constraint is vacuous)
\[
 A_D(\sigma^1,\ldots,\sigma^\ell) := \frac{1}{|D|}\sum_{x \in D} P_0(\sigma_x^1,\ldots,\sigma_x^\ell),
\]
\[
 \cE_D(\eta, \delta) := \Big\{ (\sigma^1,\ldots,\sigma^\ell) : \max_{1 \le a < b \le \ell} |R_D^{ab} - M_{ab}| < \eta \text{ and } |A_D - c_*| > \delta \Big\}.
\]

\begin{lemma}[Macroblock deviation suppression]\label{lem:macro-dev}
Fix $\beta > 1$, a one-group or two-group construction with $\ell \in \{k, 2k\}$ replicas, $\delta > 0$, and $A_0 > 0$. There is $\eta_0 = \eta_0(\beta,\ell,\delta) > 0$ such that along any sequence $(L_n, R_n)$ with $R_n \to \infty$ and $L_n / R_n^{1+c} \to \infty$,
\begin{equation}\label{eq:macro-dev}
 \lim_{n \to \infty} \sup_{r, S, P_0, \, \eta \in (0,\eta_0]}
 \E\big\la \mathbf{1}_{\cE_{D_0}(\eta,\delta)} \big\ra_{L_n, R_n} = 0,
\end{equation}
where the supremum runs over all admissible parameters ($S \in [0,1]$ or $|r| \le S \le 1$), all monomials $P_0$ of the construction, and all $0 < \eta \le \eta_0$.
\end{lemma}

\begin{proof}
We apply~\cite[Lemma~3.4]{AL26} to the zero-field SK model with $\xi(q) = \beta^2 q^2/2$ to obtain $\eta_0 = \eta_0(\beta,\ell,\delta) > 0$, $C_1, c_0 > 0$, and $M_0 \ge 1$, independent of $r, S, P_0$, and $\eta \in (0,\eta_0]$, such that for all $M \ge M_0$ and $0 < \eta \le \eta_0$,
\begin{equation}\label{eq:al-lem34}
 \E\big[G_{\mathrm{SK}, M}^{\otimes \ell}(\cE_{\{1,\ldots,M\}}(\eta,\delta))\big] \le C_1 e^{-c_0 M}.
\end{equation}
Fix $\gamma \in (0, 1/2)$ and set $\cG_\gamma := \{\sum_{D \in \cB_{\mathrm{reg}}} \mathbf{1}_{\cE_D(\eta,\delta)} \ge \gamma |\cB_{\mathrm{reg}}|\}$. By translation invariance of $\Lambda_L$,
\begin{equation}\label{eq:markov-bad}
 \E\la \mathbf{1}_{\cE_{D_0}(\eta,\delta)} \ra_{L,R} \le \gamma + \E\la \mathbf{1}_{\cG_\gamma} \ra_{L,R}.
\end{equation}
Under the decoupled block-SK model $H_B$, the regular blocks $D \in \cB_{\mathrm{reg}}$ are independent SK systems of size $W^d$. For any subset $\mathcal{S} \subset \cB_{\mathrm{reg}}$ of cardinality $s = \lceil \gamma |\cB_{\mathrm{reg}}| \rceil$, independence and~\eqref{eq:al-lem34} (once $W^d \ge M_0$) imply $\E[G_B^{\otimes \ell}(\bigcap_{D \in \mathcal{S}} \cE_D(\eta,\delta))] \le (C_1 e^{-c_0 W^d})^s$. Taking a union bound over all $\binom{|\cB_{\mathrm{reg}}|}{s} \le 2^{|\cB_{\mathrm{reg}}|}$ subsets, we obtain
\[
 \E\big[G_B^{\otimes \ell}(\cG_\gamma)\big]
 \le \exp\Big(|\cB_{\mathrm{reg}}|(\log 2 + \gamma\log_+ C_1 - \gamma c_0 W^d)\Big)
 \le \exp\Big(-\frac{\gamma c_0}{4} N\Big)
\]
for all large $R$ and $L/W$, uniformly in $r, S, P_0$, and $\eta \in (0,\eta_0]$.

We now transfer this exponential bound from $H_B$ to $H_J$. For a symmetric positive semidefinite stochastic matrix $M'$ on $\Lambda_L$ (taking $M' = J$ or the block-averaging matrix $B$), we write $H_{M'}$ for its Gaussian Hamiltonian, $\Phi_{M'} := N^{-1}\log\sum_\sigma e^{H_{M'}(\sigma)}$ for its normalized log partition function, $G_{M'}$ for its Gibbs measure, and $\Phi_{M'}(\cA) := N^{-1}\log \sum_{(\sigma^1,\ldots,\sigma^\ell)\in\cA} \exp(\sum_{a=1}^\ell H_{M'}(\sigma^a))$ whenever $\cA \neq \emptyset$. We set $\zeta := \frac{\gamma c_0}{4\beta^2 \ell^2}$ and $\cA := \cG_\gamma \cap \bigcap_{1 \le a < b \le \ell}\{|(q^{ab}, (J-B)q^{ab})| \le \zeta\}$. If $\cA \neq \emptyset$, then Jensen's inequality gives $\E\Phi_B(\cA) \le \ell p_L(\beta; B) - \gamma c_0/4$. We interpolate $H_t = \sqrt{t}\, H_J + \sqrt{1-t}\, H_B$ on the fixed constraint $\cA$: for any two tuples in $\cA$, the within-tuple covariance change per site is at most $\beta^2 \ell^2 \zeta / 2$ (diagonal terms $q^{aa} \equiv 1$ cancel), while the cross-tuple covariance change per site is bounded below by $-C_K \beta^2 \ell^2 R/(2W)$ via~\eqref{eq:kac-large} since every block in $\cB$ has minimum side at least $W$. By Gaussian integration by parts, Guerra's bound applied per block ($p_L(\beta; B) = \sum_{D \in \cB} (|D|/N)\,p_{|D|,\beta} \le P_\beta$~\cite{Guerra03}), and $P_\beta - p_L(\beta; J) \le C R^{-a}$ (Theorem~\ref{thm:main-rate-grad}(a)), we have
\[
 \E[\Phi_J(\cA) - \ell \Phi_J]
 \le -\frac{\gamma c_0}{4} + \frac{\beta^2 \ell^2}{4}\Big(\zeta + C_K \frac{R}{W}\Big) + \ell C R^{-a}
 \le -\frac{\gamma c_0}{8}
\]
for all large $R$ and $L/W$. For each ordered bond $(x,y)$, the gradient of $\Phi_J(\cA) - \ell \Phi_J$ in $g_{x,y}$ has magnitude at most $2\ell\beta\sqrt{J(x-y)/2}/N$, so the Gaussian Poincar\'e inequality yields $\operatorname{Var}(\Phi_J(\cA) - \ell \Phi_J) \le 2\ell^2\beta^2/N$. By Chebyshev's inequality,
\[
 \E[G_J^{\otimes \ell}(\cA)] \le \exp\Big(-\frac{\gamma c_0}{16} N\Big) + \frac{512 \ell^2 \beta^2}{\gamma^2 c_0^2 N},
\]
uniformly in $r, S, P_0$, and $\eta$. Writing $\Prob_{L,R}(\cdot) := \E\la \mathbf{1}_{\{\cdot\}} \ra_{L,R}$, we combine this bound with~\eqref{eq:markov-bad}, apply a union bound over pairs $a < b$, and invoke Proposition~\ref{prop:kac-sync} to send $\Prob_{L,R}(|(q^{12},(J-B)q^{12})| > \zeta) \to 0$. The upper limit is at most $\gamma$, and since $\gamma > 0$ is arbitrary,~\eqref{eq:macro-dev} follows.
\end{proof}

\begin{lemma}[Second-moment energy identity]\label{lem:energy-id}
For every fixed $\beta > 1$ and any sequence $(L_n, R_n)$ with $R_n \to \infty$ and $L_n/R_n^{1+c} \to \infty$,
\begin{equation}\label{eq:energy-id}
 \lim_{n \to \infty} \E\big\la (R_{D_0}^{12})^2 \big\ra_{L_n, R_n} = \int_0^1 q^2\,\mu_\beta(dq).
\end{equation}
In particular, any subsequential limiting overlap law of $R_{D_0}$ satisfies $\E[R_{12}\kappa(R_{12})] = B_{\mu_\beta} := \int_0^1 q\kappa(q)\,\mu_\beta(dq)$.
\end{lemma}

\begin{proof}
By Gaussian integration by parts we have $\frac{\partial}{\partial \beta'} p_{L,R}(\beta') = \frac{\beta'}{2}(1 - \E\la (q, Jq)\ra_{L,R,\beta'})$, and $p_{L,R}(\beta')$ is convex in $\beta'$. By Theorem~\ref{thm:main-rate-grad}(a), $p_{L_n, R_n}(\beta') \to P_{\beta'}$ for all $\beta'$ in a neighborhood of $\beta$ in $(1,\infty)$. By~\cite[Lemma~B.1 and Corollary~B.2]{AL26} for the pure two-spin model with $b_2 = \beta'/\sqrt{2}$, $P_{\beta'}$ is differentiable at $\beta$ with $P_\beta' = \frac{\beta}{2}(1 - \int_0^1 q^2\,\mu_\beta(dq))$. By Griffiths' lemma for convex functions, we deduce $\E\la (q, Jq)\ra_{L_n, R_n} \to \int_0^1 q^2\,\mu_\beta(dq)$, and Proposition~\ref{prop:kac-sync} implies $\E\la |(q, Jq) - (q, Bq)| \ra_{L_n, R_n} \to 0$. Translation invariance and the $O(W/L_n) \to 0$ boundary-block volume fraction then yield
\[
 \E\la (q, Bq)\ra_{L_n, R_n}
 = \big(1 - O(W/L_n)\big)\E\big\la (R_{D_0}^{12})^2 \big\ra_{L_n, R_n} + O(W/L_n),
\]
which proves~\eqref{eq:energy-id}. We multiply by $\beta^2$ to obtain $\E[R_{12}\kappa(R_{12})] = B_{\mu_\beta}$.
\end{proof}

\subsection{Site deletion, cavity decomposition, and Jensen transfer}\label{subsec:deletion-transfer}

For any finite set $A = \{x_1,\ldots,x_m\} \subset \Lambda_L$ of $m \ge 1$ distinct sites, we decompose~\eqref{eq:ham-def} as
\begin{equation}\label{eq:m-site-decomp}
 H_{L,R}(\sigma)
 = H_{L,R}^{(-A)}(\sigma^{(-A)})
 + \sum_{r=1}^m \sigma_{x_r} z_{x_r}(\sigma^{(-A)})
 + W_A(\sigma_A),
\end{equation}
where $H_{L,R}^{(-A)}$ contains all ordered pairs $(u,v)$ with $u,v \notin A$,
\[
 z_{x_r}(\sigma^{(-A)}) := \beta \sum_{y \in \Lambda_L \setminus A} \sqrt{\frac{J(x_r - y)}{2}}\,(g_{x_r, y} + g_{y, x_r})\sigma_y \qquad (1 \le r \le m),
\]
and $W_A(\sigma_A) := \beta\sum_{u,v \in A}\sqrt{J(u-v)/2}\,g_{u,v}\sigma_u\sigma_v$. Because these three pieces depend on disjoint ordered-pair Gaussians, $H_{L,R}^{(-A)}$, $z_{x_1},\ldots,z_{x_m}$, and $W_A$ are mutually independent. Conditional on $H_{L,R}^{(-A)}$, every $z_{x_r}$ is centered Gaussian with covariance
\begin{equation}\label{eq:cav-cov}
 \E\big[z_{x_r}(\sigma^a) z_{x_r}(\sigma^b) \mid H_{L,R}^{(-A)}\big]
 = \beta^2 \sum_{y \in \Lambda_L \setminus A} J(x_r - y)\sigma_y^a\sigma_y^b
 = \beta^2 (J q^{ab})_{x_r} + O(m\beta^2 R^{-d})
\end{equation}
and diagonal variance $\beta^2(1 - \sum_{y \in A} J(x_r - y)) \le \beta^2$. We write $G_{L,R}^{(-A)}$ for the reduced Gibbs measure on $\{-1,1\}^{\Lambda_L \setminus A}$ with Hamiltonian $H_{L,R}^{(-A)}$ (extended by independent fair spins on $A$ when needed), and we write $\widetilde{G}_{L,R}$ for the Gibbs measure on $\{-1,1\}^{\Lambda_L}$ with $W_A$ omitted.

\begin{lemma}[Deletion transfer and intra-$A$ removal]\label{lem:jensen-transfer}
For any subset $A \subset \Lambda_L$ of $m \ge 1$ distinct sites, all $R \ge R_0(K)$, and all $L \ge R$:
\begin{enumerate}
\item[(a)] $\E\|G_{L,R} - \widetilde{G}_{L,R}\|_{\mathrm{TV}} \le C_{\beta, K} m R^{-d/2}$, with $G_{L,R} = \widetilde{G}_{L,R}$ identically when $m = 1$.
\item[(b)] For every integer $k \ge 1$ and every measurable function $E : (\{-1,1\}^{\Lambda_L \setminus A})^k \to [0,\infty)$,
\begin{equation}\label{eq:jensen-transfer}
 \E\big[(G_{L,R}^{(-A)})^{\otimes k}(E)\big]
 \le e^{k m \beta^2 / 2}\,\E\big[G_{L,R}^{\otimes k}(E)\big].
\end{equation}
\end{enumerate}
\end{lemma}

We give the short Pinsker and Jensen proofs of Lemma~\ref{lem:jensen-transfer} in Appendix~\ref{app:kernel}.

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:main-array}}{1.2}}\label{subsec:proof-array}

\begin{proof}[Proof of Theorem~\ref{thm:main-array}]
By translation invariance of $\Lambda_{L_n}$ and Corollary~\ref{cor:kac-all}, we pick $A_0 > 0$ large enough that all windows $C_n^{(1)},\ldots,C_n^{(p)}$ sit inside $D_0 = \{0,\ldots,W-1\}^d$, where $W = \lfloor A_0 R_n^{1+c}\rfloor$. It is therefore enough to identify the limiting overlap-array law of $D_0$.

Because $\Omega$ is compact, we pass to an arbitrary subsequence along which the annealed law of $R_{D_0}$ converges weakly to a limit $\cL$. We sample an independent uniform site $U \sim \mathrm{Unif}(D_0)$. Given $U$ and $H_{L,R}^{(-U)}$, the reduced measure $G_{L,R}^{(-U)}$ is independent of the bonds incident to $U$, and Lemma~\ref{lem:jensen-transfer}(a) shows that restoring $\sigma_U$ via the independent cavity field $z_U$ recovers $G_{L,R}$ identically. We let $R_{D_0}^{\mathrm{red}, ab} := (|D_0| - 1)^{-1}\sum_{x \in D_0 \setminus \{U\}} \sigma_x^a\sigma_x^b$, which differs from $R_{D_0}^{ab}$ by at most $2 W^{-d} \to 0$. Passing to a further subsequence, we may assume that $R_{D_0}^{\mathrm{red}}$ converges weakly under $\E_{g,U}[(G_{L,R}^{(-U)})^{\otimes\infty}]$ and that the pair $(R_{D_0}, (\sigma_U^a)_{a\ge 1})$ converges weakly under $\E_{g,U}[G_{L,R}^{\otimes\infty}]$.

By the Dovbysh--Sudakov theorem~\cite{DS84,Pan13}, the limiting reduced array $R^{\mathrm{red}}$ is directed by a random probability measure $G$ on the unit ball of $\ell^2$. We claim that the limiting joint law of $(R_{D_0}, (\sigma_U^a)_{a\ge 1})$ is the successor representation $(\widehat{G}, (\epsilon^a)_{a\ge 1})$ of~\cite[Lemma~4.1]{AL26} for $\kappa(q) = \beta^2 q$ and $h = 0$: conditional on $G$, we let $Y$ be centered Gaussian on the unit ball with $\E[Y(v)Y(w) \mid G] = \beta^2(v\cdot w)$, we put $\widehat{G}(dv) := G[a_0\cosh Y]^{-1}a_0(v)\cosh(Y(v))\,G(dv)$ with the radial factor $a_0(v) := e^{\beta^2(1-\|v\|^2)/2}$, we draw $v^1, v^2, \ldots \sim \widehat{G}$ independently, and we put $M_a := \tanh(Y(v^a))$ while letting $\cR$ be the completed sigma-field of $R = (v^a \cdot v^b)_{a < b}$.

For the proof of the claim, we fix $n_{\mathrm{rep}} \ge 1$ replicas and $k_{\mathrm{aux}} \ge 1$ auxiliary replicas, all drawn i.i.d.\ from $G_{L,R}^{(-U)}$. We compare the conditional cavity covariance matrix $\Sigma^{\mathrm{cav}}$, which has off-diagonal entries $\beta^2\sum_{y \neq U} J(U-y)\sigma_y^a\sigma_y^b$ and diagonal $\beta^2(1-J(0))$, against $\Sigma^{\mathrm{blk}}$, which has off-diagonal entries $\beta^2 R_{D_0}^{\mathrm{red}, ab}$ and diagonal $\beta^2$. By Proposition~\ref{prop:kac-sync} (uniformly over $U \in D_0$) and Lemma~\ref{lem:jensen-transfer}(b) for $m=1$ and $k=2$,
\begin{equation}\label{eq:cav-blk-sync}
 \E_{g,U}\Big\la \big|\Sigma_{ab}^{\mathrm{cav}} - \Sigma_{ab}^{\mathrm{blk}}\big|^2 \Big\ra_{G_{L,R}^{(-U)}} \longrightarrow 0
 \qquad \text{for all } 1 \le a, b \le n_{\mathrm{rep}} + k_{\mathrm{aux}}.
\end{equation}
We then invoke the $m$-site auxiliary-replica limit verified in Appendix~\ref{app:two-temp} (with $m=1$ and $A_n = \{U\}$ averaged over $U \sim \mathrm{Unif}(D_0)$), which yields~\cite[(4.1)--(4.2)]{AL26}.

We next verify the remaining hypotheses of~\cite[Sections~4--7]{AL26} for $(R, \epsilon)$:
\begin{enumerate}
\item[(i)] Energy identity~\cite[(4.4)]{AL26}: $\E[R_{12}\kappa(R_{12})] = B_{\mu_\beta}$ holds by Lemma~\ref{lem:energy-id}.
\item[(ii)] Site-overlap identity~\cite[(4.5)]{AL26}: for any bounded continuous cylinder function $T$, if we average over $U \sim \mathrm{Unif}(D_0)$, then $\E_{g,U}\la T(R_{D_0})\sigma_U^1\sigma_U^2 \ra_{L,R} = \E_g\la T(R_{D_0}) R_{D_0}^{12} \ra_{L,R}$. In the limit we get $\E[T(R)\epsilon^1\epsilon^2] = \E[T(R)R_{12}]$, and therefore $\E[T(R)M_1 M_2] = \E[T(R)R_{12}]$ for all bounded Borel $T$.
\item[(iii)] Conditional moment bounds~\cite[(4.19)]{AL26}: fix a one-group or two-group construction, accuracy $\delta > 0$, admissible $0 < \eta \le \eta_0(\beta,\ell,\delta)$ from Lemma~\ref{lem:macro-dev}, parameter $S$ or $(r,S)$, monomial $P_0$, and ordered tuple $\tau = (i_1,\ldots,i_\ell)$ of distinct replica labels. We set $\pi_{\tau,U} := P_0(\sigma_U^{i_1},\ldots,\sigma_U^{i_\ell})$, $\pi_\tau := P_0(\epsilon^{i_1},\ldots,\epsilon^{i_\ell})$, and $A_{D_0} := |D_0|^{-1}\sum_{x\in D_0} P_0(\sigma_x^{i_1},\ldots,\sigma_x^{i_\ell})$. We let $C_\eta^\tau(M) := \{\max_{1 \le a < b \le \ell} |R^{i_a i_b} - M_{ab}| < \eta\}$ be the open constraint (the whole space when $\ell = 1$). For any nonnegative continuous cylinder test $T$ and cutoff $\chi(R) = \min\{1, (\eta - \max_{a<b}|R^{i_a i_b} - M_{ab}|)_+\}$ (with $\chi \equiv 1$ when $\ell = 1$), averaging over $U \sim \mathrm{Unif}(D_0)$ gives
\begin{align*}
 \big|\E_{g,U}\la T(R_{D_0})\chi(R_{D_0})(\pi_{\tau,U} - c_*)\ra_{L,R}\big|
 &= \big|\E_g\la T(R_{D_0})\chi(R_{D_0})(A_{D_0} - c_*)\ra_{L,R}\big| \\
 &\le \delta\,\E_g\la T\chi \ra_{L,R} + 2\|T\|_\infty\,\E_g\la \mathbf{1}_{\cE_{D_0}(\eta,\delta)} \ra_{L,R}.
\end{align*}
The second term goes to zero by Lemma~\ref{lem:macro-dev}, so $|\E[T\chi(\pi_\tau - c_*)]| \le \delta\,\E[T\chi]$. Hence $|\E[\pi_\tau \mid \cR] - c_*| \le \delta$ almost surely on $C_\eta^\tau(M)$, and this holds simultaneously across countably many rational parameters, group sizes, monomials, tuples, and dyadic $\delta = 2^{-k}$, as in~\cite[Proposition~4.6]{AL26}.
\item[(iv)] Zero-field flip symmetry: since $H_{L,R}$ is even, $\cL$ is invariant when we flip any finite subset of replicas $\sigma^a \mapsto -\sigma^a$.
\end{enumerate}

Aronow and Lopatto continue from here with~\cite[Propositions~4.6 and~5.4--5.6]{AL26}, which restrict the directing measure to a sphere, and with~\cite[Proposition~6.1]{AL26}, which identifies the overlap law on that sphere. They state these results for the limits of mean-field models. For our limits we use the general forms in Appendix~\ref{app:sphere}, Proposition~\ref{prop:sph-restrict} and Theorem~\ref{thm:sphere}. Items~(iii), (ii), and~(i) are the assumptions (A1), (A2), and~(A3) of Proposition~\ref{prop:sph-restrict} for the pair $(G,\widehat{G})$. Its part~(b) gives $G(S_Q) = \widehat{G}(S_Q) = 1$ almost surely. Hence the event $E_Q := \{G(S_Q) > 0\}$ has probability $1$, and part~(a) with $S = Q$ gives the hypotheses (P1)--(P3) of Theorem~\ref{thm:sphere} for $t_* = \beta^2 Q$, for $\rho$ the image of $\mu_\beta$ under $q \mapsto \beta^2 q$, and for the image of $G$ under $v \mapsto \beta v$. Theorem~\ref{thm:sphere} shows that $|R_{12}|$, averaged over $G$ and $Y$, has law $\mu_\beta$ and that the conditional law~\cite[(6.6)]{AL26}, ultrametricity, and the sign rule~\cite[(6.7)]{AL26} hold. Together with~(iv), \cite[Proposition~7.1 and Lemmas~7.2--7.3]{AL26} then reconstruct the signed array. The squared norms of the sampled vectors are functions of the overlap array~\cite[(4.7)]{AL26}. Thus every directing measure $\widehat{G}$ of $\cL$ lives on $S_Q$ almost surely (where $Q > 0$ since $\beta > 1$), and we have $\cL = \mathrm{Law}(R^{\mu_\beta, 0})$. Since $\cL$ was an arbitrary subsequential limit and $\Omega$ is compact, full-sequence convergence holds, which proves part~(a) together with ultrametricity~\cite[Corollary~1.4]{AL26}, Poisson--Dirichlet clusters~\cite[Corollary~1.5]{AL26}, and full RSB support~\cite[Theorem~1.1]{Lop26}.

For part~(b) we take bounded continuous cylinder functions $T_1,\ldots,T_r$ on $\Omega^p$ and assign them to pairwise disjoint finite blocks of replica labels $I_1,\ldots,I_r$. Since disjoint replica blocks are conditionally independent given $g$, we find that
\begin{align*}
 \E\bigg[\prod_{j=1}^r Q_{n; C^{(1)},\ldots,C^{(p)}}^g(T_j)\bigg]
 &= \E\bigg\la \prod_{j=1}^r T_j\big((R_{C_n^{(1)}},\ldots,R_{C_n^{(p)}})|_{I_j}\big) \bigg\ra_{L_n, R_n} \\
 &\longrightarrow \E\bigg[\prod_{j=1}^r (\mathrm{diag}_\# Q_{\mathrm{SK}(\beta),0}^{\mathrm{RPC}})(T_j)\bigg].
\end{align*}
By Stone--Weierstrass on the compact metrizable space $\cP(\Omega^p)$~\cite[Section~8.1]{AL26} we deduce that $Q_{n; C^{(1)},\ldots,C^{(p)}}^g \Rightarrow \mathrm{diag}_\# Q_{\mathrm{SK}(\beta),0}^{\mathrm{RPC}}$, while~\eqref{eq:main-var} and non-self-averaging follow from~\cite[Section~8.2]{AL26}.
\end{proof}

\section{Limiting quenched local spin distributions and infinite-volume passage}\label{sec:quenched-spins}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:main-spins}}{1.3}}\label{subsec:proof-spins}

\begin{proof}[Proof of Theorem~\ref{thm:main-spins}]
By translation invariance and Corollary~\ref{cor:kac-all} we may assume that $A_n \cup C_n \subset D_0 = \{0,\ldots,W-1\}^d$ with $W = \lfloor A_0 R_n^{1+c}\rfloor$ and we may replace $C_n$ by $D_0$. As in~\eqref{eq:m-site-decomp} we delete $A_n$ so that we get $G_{L_n, R_n}^{(-A_n)}$, and we pass to an arbitrary subsequence along which the reduced overlap array $R_{D_0}^{\mathrm{red}}$ on $D_0 \setminus A_n$ under $G_{L_n, R_n}^{(-A_n)}$ converges weakly, with Dovbysh--Sudakov directing measure $G$ on the unit ball of $\ell^2$.

Our first step is to identify the reduced directing measure $G$. When we restore the $m$ sites in $A_n$ via~\eqref{eq:m-site-decomp}, Lemma~\ref{lem:jensen-transfer}(a) shows that dropping $W_{A_n}$ shifts $G_{L_n, R_n}$ by $O_{m,\beta,K}(R_n^{-d/2}) \to 0$ in expected total variation. Conditional on $H_{L_n, R_n}^{(-A_n)}$ the $m$ cavity fields $z_{x_{n,1}},\ldots,z_{x_{n,m}}$ are mutually independent centered Gaussian fields whose covariances~\eqref{eq:cav-cov} satisfy, by Proposition~\ref{prop:kac-sync} and Lemma~\ref{lem:jensen-transfer}(b),
\begin{equation}\label{eq:m-site-sync}
 \lim_{n \to \infty} \max_{1 \le r \le m}
 \E\Big\la \big|\E[z_{x_{n,r}}(\sigma^a)z_{x_{n,r}}(\sigma^b) \mid H^{(-A_n)}, \sigma^a, \sigma^b] - \beta^2 R_{D_0}^{\mathrm{red}, ab}\big|^2 \Big\ra_{G_{L_n, R_n}^{(-A_n)}} = 0.
\end{equation}
The full overlaps $R_{D_0}^{ab}$ and reduced overlaps $R_{D_0}^{\mathrm{red}, ab} := |D_0 \setminus A_n|^{-1}\sum_{x \in D_0 \setminus A_n}\sigma_x^a\sigma_x^b$ differ by at most $2m/|D_0| \to 0$. When we apply the $m$-site auxiliary-replica approximation (which we verify in Appendix~\ref{app:two-temp} via~\eqref{eq:m-site-sync} and~\cite[Appendix~B.4]{AL26}), we realize the full-system directing measure $\widehat{G}$ of $R_{D_0}$ under $G_{L_n, R_n}$ as
\begin{equation}\label{eq:m-site-reweight}
 \widehat{G}(dv) = \frac{a_0(v)^m \prod_{r=1}^m \cosh(Y^{(r)}(v))}{\int a_0(w)^m \prod_{r=1}^m \cosh(Y^{(r)}(w))\, G(dw)}\, G(dv),
 \qquad a_0(v) = e^{\beta^2(1 - \|v\|^2)/2},
\end{equation}
where $Y^{(1)},\ldots,Y^{(m)}$ are independent centered Gaussian fields on the unit ball of $\ell^2$ whose covariance is $\beta^2(v \cdot w)$, while the restored spins are conditionally independent with means $\tanh(Y^{(r)}(v^a))$.

By Theorem~\ref{thm:main-array}(a) we know that $\widehat{G}(S_Q) = 1$ almost surely. Since the density in~\eqref{eq:m-site-reweight} is positive and finite $G$-almost everywhere, $G$ and $\widehat{G}$ are mutually absolutely continuous; hence $G(S_Q) = 1$ almost surely as well, and $a_0(v) = e^{\beta^2(1-Q)/2}$ cancels from~\eqref{eq:m-site-reweight}.

The law of $\widehat{G}$ alone does not invert the random $m$-site tilt~\eqref{eq:m-site-reweight}, but we can pin down $G$ if we run a second one-site cavity step. On $G_{L_n, R_n}^{(-A_n)}$ we delete an independent uniform site $U \sim \mathrm{Unif}(D_0 \setminus A_n)$ so that we form $G_{L_n, R_n}^{-(A_n \cup \{U\})}$, and along a further subsequence we let $G'$ be its directing measure. By Lemma~\ref{lem:jensen-transfer}(b) for $m+1$ deleted sites, we move cavity-covariance synchronization (Proposition~\ref{prop:kac-sync}) from $G_{L_n, R_n}$ over to $G_{L_n, R_n}^{-(A_n \cup \{U\})}$. On $D_0 \setminus A_n$ restoring the $m$ omitted sites changes any overlap $R_{D_0}^{ab}$ or monomial average $A_{D_0}$ by at most $2m/|D_0|$. Thus for any $\delta > 0$, any $0 < \eta \le \frac{1}{2}\eta_0(\beta,\ell,\delta/2)$, and all $n$ large enough that $2m/|D_0| < \min(\eta, \delta/2)$, we see that $\cE_{D_0 \setminus A_n}^{\mathrm{red}}(\eta, \delta)$ lies inside $\cE_{D_0}(2\eta, \delta/2)$, and Lemmas~\ref{lem:jensen-transfer}(b) and~\ref{lem:macro-dev} give
\[
 \E\big[(G_{L_n, R_n}^{(-A_n)})^{\otimes \ell}(\cE_{D_0 \setminus A_n}^{\mathrm{red}}(\eta, \delta))\big]
 \le e^{\ell m \beta^2 / 2}\,\E\big\la \mathbf{1}_{\cE_{D_0}(2\eta, \delta/2)} \big\ra_{L_n, R_n}
 \longrightarrow 0.
\]

When we restore $U$, the cavity limit of Appendix~\ref{app:two-temp} with $m = 1$ applies to $G_{L_n, R_n}^{-(A_n \cup \{U\})}$. It gives a successor $\widehat{G}'$ of $G'$, which is~\eqref{eq:sph-ball} with $G'$ in place of $G$, and along a further subsequence replicas from $\widehat{G}'$ and their spins have the limiting joint law of the overlap array on $D_0 \setminus A_n$ and $(\sigma_U^a)_{a \ge 1}$ under $G_{L_n, R_n}^{(-A_n)}$. So the arrays that are directed by $\widehat{G}'$ and by $G$ have the same law. In versions~1 to~3 of this paper we treated $\widehat{G}'$ and $G$ as one measure at this point. Only the laws of their overlap arrays agree, and this is enough. The squared norms of the sampled vectors are functions of the array~\cite[(4.7)]{AL26}. Hence $G(S_Q) = 1$ gives $\widehat{G}'(S_Q) = 1$ almost surely, and mutual absolute continuity gives $G'(S_Q) = 1$ almost surely. Since $U$ is uniform on $D_0 \setminus A_n$, the averaging identity of item~(iii) in the proof of Theorem~\ref{thm:main-array} holds on $D_0 \setminus A_n$ even if we drop translation invariance. With the last display it gives assumption (A1) of Proposition~\ref{prop:sph-restrict} for the pair $(G',\widehat{G}')$. By part~(a) of that proposition with $S = Q$, the hypotheses (P1)--(P3) of Theorem~\ref{thm:sphere} hold for $t_* = \beta^2 Q$ and the image of $G'$ under $v \mapsto \beta v$. We do not need the energy identity here, since it serves only to find the sphere, and we already know the sphere. We combine Theorem~\ref{thm:sphere} with zero-field flip symmetry of $G_{L_n, R_n}^{(-A_n)}$ and~\cite[Proposition~7.1 and Lemmas~7.2--7.3]{AL26}. We find that the array directed by $\widehat{G}'$ has law $\mathrm{Law}(R^{\mu_\beta, 0})$, and therefore that the annealed overlap-array law of $G$ is $\mathrm{Law}(R^{\mu_\beta, 0})$. By the disjoint-replica-block argument~\cite[Section~8.1]{AL26} and uniqueness of the directing measure up to linear isometry on the closed linear span of its support~\cite[Theorem~1.2 and Proposition~1.3]{AC12} (as in~\cite[Section~8.4]{AL26}), $G$ has, up to linear isometry, the law of the symmetrized cascade $\frac{1}{2}(G_{\mu_\beta}^{\mathrm{RPC}} + (-\mathrm{id})_\# G_{\mu_\beta}^{\mathrm{RPC}})$ on $S_Q$.

Next we prove joint convergence of the quenched spin and overlap laws from the $m$-site cavity limit above. The covariances $\beta^2(v \cdot w)$ of $Y^{(1)},\ldots,Y^{(m)}$ given $G$ and the overlaps $v^a \cdot v^b$ depend only on inner products. A linear isometry on the closed linear span of the support of $G$ therefore does not change the joint law, given $G$, of the restored spins and the overlap array, and we may take $G$ to be the symmetrized cascade of Section~\ref{subsec:model}. We fix $n_{\mathrm{rep}} \ge 1$, signs $(e^1,\ldots,e^{n_{\mathrm{rep}}}) \in (\{-1,1\}^m)^{n_{\mathrm{rep}}}$, and a bounded continuous cylinder test $T$ on a finite set of replica labels $I_T$ that is disjoint from $\{1,\ldots,n_{\mathrm{rep}}\}$. For any $b \in I_T$, if we sum over the unspecified spins $\sigma_{A_n}^b \in \{-1,1\}^m$, then $Z_{[m]}^{-1}\prod_{r=1}^m \frac{1}{2}e^{e_r^b Y^{(r)}(v^b)}\,G(dv^b)$ turns into $\widehat{G}_{[m]}(dv^b)$, whereas if we integrate out $v^1,\ldots,v^{n_{\mathrm{rep}}}$ given $(G, Y^{(1)},\ldots,Y^{(m)})$, then we get the quenched spin weights $\mu_{\mathrm{SK}(\beta); [m]}^{\mathrm{quench}}(e^a)$. Thus
\[
 \E\Big\la T(R_{D_0}|_{I_T}) \prod_{a=1}^{n_{\mathrm{rep}}} \mathbf{1}\{\sigma_{A_n}^a = e^a\} \Big\ra_{L_n, R_n}
 \longrightarrow
 \E\bigg[ \widehat{Q}_{[m]}^{\mathrm{RPC}}(T) \prod_{a=1}^{n_{\mathrm{rep}}} \mu_{\mathrm{SK}(\beta); [m]}^{\mathrm{quench}}(e^a) \bigg].
\]
For $T_1,\ldots,T_s$ we multiply over pairwise disjoint finite replica blocks that are disjoint from $\{1,\ldots,n_{\mathrm{rep}}\}$. Since the limit is unique, Stone--Weierstrass on $\cP(\{-1,1\}^m) \times \cP(\Omega)$ gives part~(a), and uniformity over all $m$-element subsets of $D_0$ follows since the convergence holds along any sequence $(A_n)$.

For part~(b), any continuous function on the compact metrizable space $\cP(\{-1,1\}^{\Z^d})$ is a uniform limit of polynomials in finite-set evaluations $\mu \mapsto \mu(\sigma_A = e)$. When we apply part~(a) to every fixed finite subset $A \subset \Z^d$, we get $G_{L_n, R_n} \Rightarrow \Gamma_{\mathrm{SK}(\beta)}$ in $\cP(\{-1,1\}^{\Z^d})$.
\end{proof}

\subsection{Proof of Corollary~\texorpdfstring{\ref{cor:inf-vol-first}}{1.5}}\label{subsec:proof-inf-vol}

\begin{proof}[Proof of Corollary~\ref{cor:inf-vol-first}]
We fix $k \in \{1,2\}$ and inverse temperatures $\beta_1,\ldots,\beta_k > 1$. For each $R \ge 1$ we let $(\Gamma_R^{(\beta_1)},\ldots,\Gamma_R^{(\beta_k)})$ be a subsequential limit in distribution in $\cP(\{-1,1\}^{\Z^d})^k$ of $(G_{L,R,\beta_1},\ldots,G_{L,R,\beta_k})$ with common disorder $g$ as $L \to \infty$, and we let $\Phi_R : \cP(\{-1,1\}^{\Z^d})^k \to \R$ be any uniformly bounded sequence of continuous functionals where $\Phi_R$ depends only on spin marginals inside a finite cube $[-M_R, M_R]^d \subset \Z^d$. That class covers every continuous test of the quenched overlap array on finite windows $C_R^{(j)}$, every quenched spin marginal test on finite $A_R$, every finite-dimensional weak-topology test on $\cP(\{-1,1\}^{\Z^d})$, every cross-temperature overlap second moment $\la R_{C_R}(\sigma,\tau)^2 \ra$, and both $\la \psi(|R_{C_R}^{12}|) \ra$ and $\la \psi(|R_{C_R}^{12}|) \ra^2$ for any bounded Borel $\psi : [0,1] \to \R$, since $R_{C_R}^{12}$ takes only finitely many values on a fixed finite window $C_R$.

Suppose that $\E[\Phi_{R_n}(G_{L_n,R_n,\beta_1},\ldots,G_{L_n,R_n,\beta_k})] \to \lambda$ along every sequence where $R_n \to \infty$, $L_n / R_n^{1+c} \to \infty$, and $L_n > 2 M_{R_n}$. Assume for contradiction that $|\E[\Phi_{R_n}(\Gamma_{R_n}^{(\beta_1)},\ldots,\Gamma_{R_n}^{(\beta_k)})] - \lambda| \ge \varepsilon > 0$ along some sequence $R_n \to \infty$. Since $\Phi_{R_n}$ is bounded and continuous on $\cP(\{-1,1\}^{\Z^d})^k$ at fixed $R_n$, weak convergence along the defining $L \to \infty$ subsequence allows us to pick $L_n > \max(n R_n^{1+c}, 2 M_{R_n})$ so that all windows and sites lie inside $[-L_n/2, L_n/2)^d$ and
\[
 \Big|\E\big[\Phi_{R_n}(G_{L_n,R_n,\beta_1},\ldots,G_{L_n,R_n,\beta_k})\big]
     - \E\big[\Phi_{R_n}(\Gamma_{R_n}^{(\beta_1)},\ldots,\Gamma_{R_n}^{(\beta_k)})\big]\Big| < \frac{\varepsilon}{2}.
\]
Then $R_n \to \infty$, $L_n/R_n^{1+c} \to \infty$, and $L_n > 2 M_{R_n}$, yet we have $|\E[\Phi_{R_n}(G_{L_n,R_n,\beta_1},\ldots,G_{L_n,R_n,\beta_k})] - \lambda| \ge \varepsilon/2$ for all $n$, which is a contradiction. Hence $\E[\Phi_R(\Gamma_R^{(\beta_1)},\ldots,\Gamma_R^{(\beta_k)})] \to \lambda$ as $R \to \infty$. For any bounded Borel $\psi$ whose discontinuity set has $\mu_\beta$-measure zero we have $\operatorname{Var}(\la \psi(|R_{C_R}^{12}|) \ra_{\Gamma_R}) = \E[\la\psi(|R_{C_R}^{12}|)\ra_{\Gamma_R}^2] - (\E[\la\psi(|R_{C_R}^{12}|)\ra_{\Gamma_R}])^2 \to \frac{1}{3}\operatorname{Var}_{\mu_\beta}(\psi)$, and we thus transfer Theorems~\ref{thm:main-array}, \ref{thm:main-spins}, and~\ref{thm:main-chaos} to the infinite-volume-first limit.
\end{proof}

\section{Zero-field local temperature chaos}\label{sec:temperature}

Here we fix distinct inverse temperatures $\beta_1, \beta_2 > 1$ at zero external field, where replicas of both types share the same Gaussian disorder $g$ and are independent given $g$. Our proof adapts the two-temperature cavity method of~\cite[Section~9]{AL26}, but in the Kac model the cavity field covariance is the $J$-weighted average while a sampled spin reflects the local window average. Throughout the argument we retain both Gram arrays until the end, and we then remove any invisible Fourier modes with a measurable sign reflection on an orthogonal subspace.

\subsection{Two arrays at one location}\label{subsec:two-arrays}

We let $C_R \subset \Lambda_L$ be a cube centered at the origin whose side satisfies $m_R \to \infty$ and $m_R \le \sqrt{R}$. For replica labels $i, j$ of types $a(i), a(j) \in \{1,2\}$ we write $q_x^{ij} = \sigma_x^i \sigma_x^j$. Along any sequence where $R \to \infty$ and $L/R^{1+c} \to \infty$ we pass to an arbitrary subsequential joint limit of the off-diagonal arrays
\[
 U_{ij}^R := |C_R|^{-1}\sum_{x \in C_R} q_x^{ij},
 \qquad
 X_{ij}^R := \sum_{x \in \Lambda_L} J(x) q_x^{ij},
\]
together with the spins $\epsilon_i$ at an independent uniform site of $C_R$. Let $U, X, \epsilon$ be those limits, and let $\cR$ be the completed sigma-field that $(U_{ij}, X_{ij})_{i<j}$ generates. For any distinct $i \neq j$,
\begin{equation}\label{eq:local-site}
 \E[\epsilon_i \epsilon_j \mid \cR] = U_{ij},
\end{equation}
because before we take the limit the uniform site averages $q_x^{ij}$ over $C_R$ identically. If $a(i) = a(j) = a \in \{1,2\}$, then we have $U_{ij} = X_{ij}$ by Corollary~\ref{cor:kac-all}, and by Theorem~\ref{thm:main-array}(a) we know that the common marginal array is the symmetrized SK array $R^{\mu_a, 0}$ where $\mu_a = \mu_{\beta_a}$ and $Q_a = \max\operatorname{supp}\mu_a \in (0,1)$. On the diagonal of the limiting Gram arrays we set $U_{ii} = X_{ii} = Q_{a(i)}$, while $\epsilon_i^2 = 1$.

For unscaled covariance $q^2/2$ we let $m_a(q)$ and $c_{a,k}(q) = \E_{\mathrm{sc}} m_a(q)^k$ be as in~\cite[(9.3), Lemma~9.3]{AL26}. Conditional on $\cR$, both the one-group spin bound~\cite[(9.6)]{AL26} and the two-group analogue of~\cite[(4.19)]{AL26} hold whenever all labels in a tuple share one type. To see why, we multiply our spin monomial by any bounded nonnegative continuous cylinder test of both arrays and by a continuous cutoff for the same-type overlap event; when we average over the uniform site in $C_R$ we get the $C_R$-average of the monomial. By Proposition~\ref{prop:kac-mono} and Corollary~\ref{cor:kac-all} we may swap both that monomial average and the overlap constraint for the ones on $D_0$ (of side $\lfloor R^{1+c}\rfloor$) while the joint test is unchanged. On the exceptional event we bound the test by its sup norm, we integrate out every unused replica of both types, and we apply Lemma~\ref{lem:macro-dev}. Thus our bound carries over to the joint limit across countably many rational levels, tuples, signs, and accuracies, as in~\cite[Proposition~4.6]{AL26}.

\subsection{The cavity law with an extra Gram coordinate}\label{subsec:extra-gram}

In our reduced system we delete the uniform site $w \in C_R$ and leave it out of both weighted overlaps; given $w$, the reduced Gibbs laws are independent of every bond that meets $w$. When we restore $\sigma_w$, the unscaled Gaussian field has covariance $\sum_{y \neq w} J(w - y) q_y^{ij}$, and we have
\[
 \Big|\sum_{y \neq w} J(w - y) q_y^{ij} - \sum_{y \neq w} J(y) q_y^{ij}\Big|
 \le \sum_y |J(w - y) - J(y)| \le C \frac{|w|}{R} = O(R^{-1/2})
\]
uniformly over all configurations. The diagonal is $1 - J(0) \to 1$, and restoring $w$ shifts both arrays by at most $|C_R|^{-1} + \|J\|_\infty = o(1)$.

We map each type into $B_{\ell^2} \times B_{\ell^2}$ via $\sigma \mapsto (u(\sigma), v(\sigma))$, where $u$ has entries $|C_R|^{-1/2}\sigma_y$ ($y \in C_R \setminus \{w\}$) and $v$ has entries $\sqrt{J(y)}\,\sigma_y$ ($y \in \Lambda_L \setminus \{w\}$), which gives us a random probability on $B_{\ell^2} \times B_{\ell^2}$ for each type. In each coordinate we pick an orthonormal basis ordered by decreasing eigenvalues $\lambda_1 \ge \lambda_2 \ge \cdots \ge 0$ of the uncentered second-moment operator of the equal mixture of both types. Since $\sum_j \lambda_j \le 1$, our mean squared tail inner product past $k$ obeys $\sum_{j > k}\lambda_j^2 \le \lambda_{k+1}\sum_{j>k}\lambda_j \le 1/(k+1)$, which costs at most a factor of $4$ when we fix the types. Along a subsequence we pick a weak limit $(G_1, G_2)$ on $B_{\ell^2} \times B_{\ell^2}$ and we let $z(v)$ be a common isonormal Gaussian field on the second coordinate; from that pair we get the joint cavity representation and field identities below, which we prove in Appendix~\ref{app:two-temp}.

\begin{lemma}[Two-coordinate cavity representation and conditional field laws]\label{lem:two-coord-cav}
There is a joint random pair $(G_1, G_2)$ of probability measures on $S_{Q_1} \times S_{Q_1}$ and $S_{Q_2} \times S_{Q_2}$, together with a conditionally independent isonormal Gaussian field $z$ on the second coordinate, such that the tilted measures
\[
 \widehat{G}_a(du, dv) = \frac{\cosh(\beta_a z(v))}{G_a[\cosh(\beta_a z)]}\, G_a(du, dv) \qquad (a \in \{1,2\})
\]
realize the joint limit via conditionally independent draws $(u_i, v_i) \sim \widehat{G}_{a(i)}$:
\[
 U_{ij} = u_i \cdot u_j, \qquad X_{ij} = v_i \cdot v_j, \qquad Y_i = \beta_{a(i)} z(v_i), \qquad M_i = \tanh Y_i,
\]
with $\E[M_i M_j \mid \cR] = U_{ij}$ for all $i \neq j$. Moreover:
\begin{enumerate}
\item[(a)] Conditional on $\cR$, any same-type pair $(M_1, M_2)$ has the two-branch scalar law~\cite[(4.16)]{AL26} at level $Q_a$ with branching level $r = |X_{12}|$ and sign $\operatorname{sgn}(X_{12})$ on the second coordinate; in particular $\E[M_i^2 \mid \cR] = Q_{a(i)}$, and the conditional laws of $Y_i = \operatorname{arctanh} M_i$ and of $(Y_i, Y_j)$ depend only on the type and $X_{ij}$.
\item[(b)] For any finite label set $I$ with $n_b$ labels of type $b \in \{1,2\}$, fresh type-$b$ label $b+$, $K_{ij}^* := \beta_{a(i)}\beta_{a(j)} X_{ij}$, any bounded test $T$ of both arrays on $I$, and any $\phi \in C^1(\R^I)$ growing at most exponentially with its first derivatives (with coefficients depending measurably and uniformly on both arrays on $I$),
\begin{equation}\label{eq:two-array-ibp}
 \E[T Y_i \phi(Y)]
 = \E\bigg[T\bigg(\sum_{j \in I} K_{ij}^*(\partial_j \phi(Y) + \phi(Y) M_j)
   - \phi(Y)\sum_{b=1}^2 n_b K_{i, b+}^* M_{b+}\bigg)\bigg].
\end{equation}
\end{enumerate}
\end{lemma}

\subsection{Identities and a possible tie}\label{subsec:ties}

Here we fix two type-$a$ reference labels $1, 2$ and restrict first to $r = X_{12} \ge \eta > 0$. We set $Q = Q_a$, and for any label $j$ we write $x = X_{1j}$, $y = X_{2j}$, $\tilde{x} = U_{1j}$, and $\tilde{y} = U_{2j}$. In what follows we use the test functions
\begin{equation}\label{eq:kac-tests}
 |sx + ty| \quad (s, t \in \R), \qquad (x - y) \tilde{x}, \qquad (y - x) \tilde{y}.
\end{equation}

\begin{lemma}[Two-array IBP identity and cross-type vanishing]\label{lem:kac-ibp-vanish}
For every test $h_j$ in~\eqref{eq:kac-tests}, and for their finite linear combinations and uniform limits with continuous coefficients in $r$, any finite set $I \supset \{1,2\}$ and any bounded test $T$ of both arrays on $I$ supported on $\{r \ge \eta\}$ satisfy
\begin{equation}\label{eq:kac-ibp}
 \sum_{b=1}^2 n_b \beta_b\,\E[T h_{b+}]
 = \sum_{j \in I} \beta_{a(j)}\,\E[T h_j] - \beta_a\,\E[T c_h(r)],
\end{equation}
where $c_h(r) := h_1 + h_2 - 2\E[h_{a+} \mid r]$ depends only on the two same-type references as in~\cite[(9.11)--(9.12)]{AL26}. If such a test $h(x, y, \tilde{x}, \tilde{y})$ is continuous, vanishes at $(0,0,0,0)$, and vanishes at the two references and on almost every additional same-type label, then it also vanishes on the opposite type $b = 3 - a$.
\end{lemma}

In Appendix~\ref{app:two-temp} we prove Lemma~\ref{lem:kac-ibp-vanish} when we tilt~\eqref{eq:two-array-ibp} exponentially and run the marked-coordinate version of~\cite[Lemma~9.8]{AL26}. From Lemma~\ref{lem:kac-ibp-vanish} we now read off three algebraic constraints that force any nonzero cross-temperature coupling to spread ultrametrically across same-type clusters, which is what locks the two temperatures' scalar laws together in Section~\ref{subsec:chaos-finish}.

First we apply the vanishing criterion to $|x| + |y| - |x+y|$, $(r|x| - Q|y|)_+$, and $(r|y| - Q|x|)_+$. All three vanish on same-type triples by signed ultrametricity and $|x|, |y| \le Q$ (as in~\cite[Lemma~9.9]{AL26}), and thus for any opposite-type label either $x = y = 0$ or
\begin{equation}\label{eq:kac-ratio}
 xy > 0, \qquad r|x| \le Q|y|, \qquad r|y| \le Q|x|.
\end{equation}
Next we let $D := \max\{\min(|x|,|y|), (r/Q)\max(|x|,|y|)\}$ and we consider $(x - y) r x / D$ (which is zero at the origin). Since that function is continuous, even, and positively homogeneous of degree one in $(x,y)$, on $r \ge \eta$ we approximate it uniformly by linear combinations of absolute linear forms whose coefficients are continuous in $r$~\cite[proof of Lemma~9.9]{AL26}. When we subtract $(x-y)\tilde{x}$, we obtain a test that vanishes at the two references and on same-type triples (where $\tilde{x} = x$, and $D = r$ if $x \neq y$); by Lemma~\ref{lem:kac-ibp-vanish} it vanishes on the opposite type as well. If we swap $1$ and $2$, then whenever $x \neq y$ we have
\begin{equation}\label{eq:kac-unequal}
 (\tilde{x}, \tilde{y}) = \frac{r}{\min(|x|, |y|)}(x, y).
\end{equation}
Along a countable sequence we send $\eta \downarrow 0$ and apply zero-field sign flips so that these bounds hold simultaneously for all countably many sampled triples.

In the tie case $x = y \neq 0$, a third-label Gram projection argument in Appendix~\ref{app:two-temp} produces a type-$a$ label with $|X_{3j}| < |x|$ and shows that $\tilde{x} = \tilde{y}$ with the common sign of $x$ and $y$; by the same argument, if $X_{ij} \neq 0$, then $U_{ij} \neq 0$ with the same sign. Once we combine~\eqref{eq:kac-ratio}, \eqref{eq:kac-unequal}, and the tie case $x = y \neq 0$, we see that for positively aligned same-type references with $r > 0$, if either cross covariance is nonzero, then both are nonzero, $(\tilde{x}, \tilde{y})$ share their sign, and
\begin{equation}\label{eq:kac-min}
 \tilde{x} \neq \tilde{y} \implies \min(|\tilde{x}|, |\tilde{y}|) = r.
\end{equation}

\subsection{Forcing a common scalar law and orthogonal sign reversal}\label{subsec:chaos-finish}

\begin{proof}[Proof of Theorem~\ref{thm:main-chaos}]
First we prove that $X_{ij} = 0$ almost surely for every cross-temperature pair $(i, j)$. Suppose for contradiction that some cross covariance is nonzero with positive probability. Since $X_{ij} \neq 0$ implies $U_{ij} \neq 0$ of the same sign, after we orient signs we find a positive-probability event where a cross pair $(1, 2)$ of types $1$ and $2$ satisfies $X_{12} > 0$ and $U_{12} > s_0$ for some deterministic $s_0 > 0$. By~\cite[Theorem~1.1]{Lop26} we know that $\operatorname{supp}\mu_a = [0, Q_a]$ for both $a = 1, 2$. We fix a rational $q \in (0, \min(Q_1, Q_2, s_0^2)) \cap \mathbb{Q}$ and any $\delta > 0$, and we choose a rational interval $[q_-, q_+) \subset (q - \delta, q + \delta) \cap (0, \min(Q_1, Q_2, s_0^2))$ that has positive mass under both $\mu_1$ and $\mu_2$. Around each reference we invoke~\cite[Lemma~9.10]{AL26} so that we obtain infinitely many oriented same-type labels whose mutual overlaps and overlaps with their reference all lie in $[q_-, q_+)$. By~\eqref{eq:kac-ratio} any selected label has positive $X$ with the opposite reference, while by~\eqref{eq:kac-min} its $U$-overlap with the opposite reference is either its same-type overlap in $[q_-, q_+)$ or $U_{12} > s_0$. If $\mathcal{S}$ is any finite set of size $n$ of type-$1$ selected labels whose $U$-overlap with reference $2$ exceeds $s_0$, then the Gram row-sum bound in the $u$-coordinate yields
\[
 n s_0^2 < \sum_{j \in \mathcal{S}} (u_j \cdot u_2)^2 \le (Q_1 + n q_+) Q_2.
\]
Since $q_+ Q_2 < q_+ < s_0^2$, we have $n < Q_1 Q_2 / (s_0^2 - q_+ Q_2)$. Only finitely many labels in each family have $U$-overlap $> s_0$ with the opposite reference; we discard them and retain the first $k$ remaining labels in each family.

Between our two retained families every cross pair has positive $X$ by~\eqref{eq:kac-ratio} propagated from a reference, and every cross pair satisfies $U \ge q_-$ since otherwise~\eqref{eq:kac-min} applied to reference $2$, the type-$2$ label, and the type-$1$ label would give a contradiction. Both selections depend only on $\cR$. For $a \in \{1,2\}$ we let $B_a$ be the average of the $k$ oriented spins in family $a$, and on our event~\eqref{eq:local-site} yields $\E[(B_1 - B_2)^2 \mid \cR] \le 2/k + 2(q_+ - q_-) \le 2/k + 4\delta$. For any fixed integer $p \ge 1$ and accuracy $\vartheta > 0$ we pick $\delta$ small enough that both one-group spin bounds of Section~\ref{subsec:two-arrays} apply, and when we count repeated indices we get $|\E[B_a^p \mid \cR] - c_{a,p}(q)| \le \vartheta + p(p-1)/k$. Since $x \mapsto x^p$ is $p$-Lipschitz on $[-1,1]$, if we send $k \to \infty$ and then $\delta, \vartheta \downarrow 0$, then we find $c_{1,p}(q) = c_{2,p}(q)$ for all $p \ge 1$. Those moments fix the law of $|m_a(q)|$ on $[0,1]$, which contradicts~\cite[Lemma~9.3]{AL26} since $\beta_1 \neq \beta_2$.

Thus $X_{ij} = 0$ almost surely across types in every subsequential limit, and we now show that $U_{ij} = 0$ as well with no need to invert $K$. For almost every pair $(G_1, G_2)$ we see that $v \cdot w = 0$ holds $(\widehat{G}_1 \otimes \widehat{G}_2)$-almost everywhere; by mutual absolute continuity it holds $(G_1 \otimes G_2)$-almost everywhere, and by continuity it extends to the norm supports. Hence the closed linear spans $V_1, V_2 \subset \ell^2$ that the $v$-supports of $G_1$ and $G_2$ generate are orthogonal. Moreover, the orthogonal projection $P_{V_1}$ onto $V_1$ is a measurable function of $G_1$, since it is the strong limit of $T_1(T_1 + n^{-1}I)^{-1}$ as $n \to \infty$, where $T_1 = \int v \otimes v\, G_1(du, dv)$ is positive and compact with kernel $V_1^\perp$.

On $\ell^2$ we let $S := I - 2 P_{V_1}$ be the orthogonal reflection that equals $-I$ on $V_1$ and $+I$ on $V_1^\perp \supset V_2$. Conditional on $(G_1, G_2)$ the reflected field $\tilde{z}(v) := z(Sv)$ has the same isonormal Gaussian law as $z$. Since $\tilde{z} = -z$ on $V_1$ and $\tilde{z} = +z$ on $V_2$, when we replace $z$ by $\tilde{z}$ we leave both $\cosh(\beta_1 z)$ and $\cosh(\beta_2 z)$ fixed pointwise. Hence we keep $\widehat{G}_1$, $\widehat{G}_2$, and the joint law of $(G_1, G_2, (u_i, v_i)_{i \ge 1})$ unchanged (along with both arrays $U$ and $X$), yet we negate $M_i M_j$ for every cross-temperature pair $(i, j)$. Thus
\[
 U_{ij} = \E[M_i M_j \mid \cR] = -\E[M_i M_j \mid \cR] = 0
 \qquad \text{almost surely.}
\]
Since our subsequential limit was arbitrary, we deduce by compactness and boundedness that $\E\la R_{C_R}(\sigma,\tau)^2 \ra \to 0$ on every sequence of cubes $C_R$ whose side satisfies $m_R \to \infty$ and $m_R \le \sqrt{R}$.

Finally, let $C_n \subset \Lambda_{L_n}$ be any sequence of deterministic growing cubic windows of side $s_n \to \infty$ ($s_n \le L_n$), and let $m_n := \lfloor \min(\sqrt{s_n}, \sqrt{R_n}) \rfloor \to \infty$. Inside $C_n$ we tile with disjoint translates of the $m_n$-cube, where the leftover boundary strip has relative volume $O(m_n / s_n) \to 0$. When we apply Jensen's inequality to the tile average and use translation invariance of $\Lambda_{L_n}$, we find that $\E\la R_{C_n}(\sigma,\tau)^2 \ra_{L_n, R_n} \to 0$, and that proves~\eqref{eq:main-chaos}.
\end{proof}

\section{Discussion}\label{sec:discussion}

We have proved the unperturbed zero-field SK Parisi picture in the Kac limit for all $d \ge 1$ and all admissible profiles where $\widehat{K} \ge 0$. We obtain a polynomial rate for the free energy, we prove that local overlaps synchronize past the range $R$ to the full SK cascade with ultrametricity, we find the quenched spin and infinite-volume Gibbs limits, and we show zero-field temperature chaos on all growing cubes. Yet four open problems remain, since we send $R \to \infty$ after $L \to \infty$ (or take $L \gg R^{1+c}$).

\begin{openquestion}[Fixed finite range]\label{oq:fixed-range}
For a fixed, large but finite interaction range $R$ in dimension $d \ge 3$ (and ultimately for the nearest-neighbor Edwards--Anderson model), is the overlap distribution of an infinite-volume Kac Gibbs state or Aizenman--Wehr metastate non-trivial on macroscopic scales?
\end{openquestion}

Since our theorems are proved in the Kac limit $R \to \infty$, we do not know whether replica symmetry breaking survives at a fixed finite range $R$, where domain walls and droplet fluctuations compete with mean-field order.

\begin{openquestion}[Maximum synchronization length]\label{oq:sync-length}
Let $\ell_{\mathrm{sync}}(R)$ be the largest window diameter on which the local overlap array of the unperturbed zero-field Kac spin glass at $\beta > 1$ converges to a single copy of the SK Ruelle cascade. Theorem~\ref{thm:main-array} gives $\ell_{\mathrm{sync}}(R) \ge R^{1+c}$ for all $c < a(d)/12$. Does $\ell_{\mathrm{sync}}(R)$ grow polynomially in $R$ with a sharp exponent, or faster?
\end{openquestion}

Here $c < a(d)/12$ is a direct consequence of~\eqref{eq:kac-gradient}: if we could improve that gradient bound from $R^{-a(d)/6}$ to $R^{-a(d)}$, then our proved window would widen to $c < a(d)/2$.

\begin{openquestion}[Non-zero external field and mixed $p$-spin Kac models]\label{oq:external-field}
At non-zero external field $h \neq 0$ in the low-temperature phase, does the unperturbed Kac overlap array converge to the Ruelle cascade of the Parisi measure $\mu_{\beta,h}$?
\end{openquestion}

For $h \neq 0$ and mixed even $p$-spin models, Aronow and Lopatto~\cite{AL26} already have the mean-field result. If we want the same results for Kac spin glasses at $h \neq 0$, then we would need a free-energy rate and a block-SK transfer where we no longer have the zero-field flip symmetry that we used in Theorems~\ref{thm:main-array} and~\ref{thm:main-chaos}.

\begin{openquestion}[Sharp Kac free-energy rate]\label{oq:free-energy-rate}
What is the sharp order of $P_\beta - p_{L,R}(\beta)$ as $R \to \infty$ for $\beta > 1$?
\end{openquestion}

Here $a(d) = 7d/(7d+10) < 1$ is what we get when we balance the Aronow--Lopatto $N^{-7/10}$ block bias against the $O(\ell/R)$ oscillation error in Proposition~\ref{prop:lower}, so it is still open whether the true decay is faster.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Technical kernel, swap, and transfer proofs}\label{app:kernel}

In this appendix we collect the proofs of Proposition~\ref{prop:lower}, Lemmas~\ref{lem:osc}, \ref{lem:kac-hellinger}, \ref{lem:kac-swap}, and~\ref{lem:jensen-transfer}, and Proposition~\ref{prop:kac-mono}.

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
We write $L = k_0 \ell + r$ with $k_0 \ge 1$ and $0 \le r < \ell$. We partition $\Z/L\Z$ into $k_0$ consecutive intervals of length $\ell$ and merge the remainder $r$ into the last interval, so its length is $\ell + r < 2\ell$. Taking $d$-fold products partitions $\Lambda_L$ into boxes $B_1,\ldots,B_M$ with $N_i := |B_i| \in [\ell^d, 2^d\ell^d)$ and all sides less than $2\ell$. Write $\iota(x)$ for the box index of $x$.

Let $H_B$ be the independent ordered-pair block-SK Hamiltonian on $B_1,\ldots,B_M$, with covariance $C_B(\sigma^1,\sigma^2) = \frac{\beta^2}{2}\sum_{i=1}^M N_i Q_i^2$ where $Q_i := N_i^{-1}\sum_{x \in B_i} q_x$. Since $N_i \ge \ell^d \ge 2$,~\cite[Theorem~1.1]{AL7/10} gives
\[
 p_L(\beta; B) = \sum_{i=1}^M \frac{N_i}{N}\, p_{N_i,\beta} \ge P_\beta - C_\beta \ell^{-7d/10}.
\]
Applying~\eqref{eq:gauss-interp} to $X = H_J$ and $Y = H_B$, we find $\Delta(\sigma,\sigma) = 0$ and $\Delta(\sigma,\sigma) - \Delta(\sigma^1,\sigma^2) = \frac{\beta^2}{2}\Gamma(q)$ with $\Gamma(q) := \sum_{i=1}^M N_i Q_i^2 - \sum_{x,y \in \Lambda_L} J(x-y) q_x q_y$. Set $\bar{J}_{ij} := (N_i N_j)^{-1}\sum_{x \in B_i,\, y \in B_j} J(x-y)$, $W_{ij} := \sqrt{N_i N_j}\,\bar{J}_{ij}$, and $v_i := \sqrt{N_i} Q_i$, so $\sum_{x,y} \bar{J}_{\iota(x)\iota(y)} q_x q_y = v^\top W v$. By Schur's test with weights $h_i = \sqrt{N_i}$,
\[
 \frac{1}{h_i}\sum_{j=1}^M W_{ij} h_j
 = \frac{1}{N_i}\sum_{x \in B_i}\sum_{y \in \Lambda_L} J(x-y) = 1,
\]
so $\|W\|_{2\to 2} \le 1$ and $v^\top W v \le \sum_i N_i Q_i^2$. For $E_{xy} := J(x-y) - \bar{J}_{\iota(x)\iota(y)}$, any $x, x' \in B_i$ and $y, y' \in B_j$ satisfy $|(x'-y') - (x-y)|_\infty \le 4\ell$, so $|E_{xy}| \le \mathrm{Osc}_{4\ell} J(x-y)$ and $\sum_{x,y}|E_{xy}| \le N\omega_{4\ell}(J)$. Thus $\Gamma(q) \ge -N\omega_{4\ell}(J)$ and $\varphi'(t) \ge -\frac{\beta^2}{4}\omega_{4\ell}(J)$. Integrating over $t \in [0,1]$ proves~\eqref{eq:prop-lower}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:osc}]
Periodization gives $\mathrm{Osc}_\rho J_{R,L}(x) \le \sum_{z \in \Z^d} \mathrm{Osc}_\rho J_R(x + Lz)$, so summing over $x \in \Lambda_L$ yields $\omega_\rho(J_{R,L}) \le \sum_{y \in \Z^d} \mathrm{Osc}_\rho J_R(y)$. Every term is at most $\mathrm{Lip}(K)\rho/(R Z_R)$ and vanishes unless $|y|_\infty \le r_K R + \rho \le (r_K + 1)R$, a set of at most $(2(r_K+1)R + 1)^d \le (2r_K+3)^d R^d$ lattice sites.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:kac-hellinger}]
We first prove the periodization contraction (the first inequality in~\eqref{eq:kac-hellinger}). For each residue class $x \in \Lambda_L$, we define nonnegative $\ell^2(\Z^d)$ vectors $a^{(x)}_z := \sqrt{J_{R,s}(x+Lz)}$ and $b^{(x)}_z := \sqrt{J_R(x+Lz)}$. Since $J_s(x) = \|a^{(x)}\|_2^2$ and $J(x) = \|b^{(x)}\|_2^2$, the reverse triangle inequality in $\ell^2(\Z^d)$ gives
\[
 \big(\sqrt{J_s(x)} - \sqrt{J(x)}\big)^2
 = \big|\|a^{(x)}\|_2 - \|b^{(x)}\|_2\big|^2
 \le \|a^{(x)} - b^{(x)}\|_2^2
 = \sum_{z \in \Z^d} \big(\sqrt{J_{R,s}(x+Lz)} - \sqrt{J_R(x+Lz)}\big)^2.
\]
Summing over $x \in \Lambda_L$, we obtain the first inequality in~\eqref{eq:kac-hellinger} for all $L \ge 1$.

We next prove the second bound on $\Z^d$. On $\{y \in \Z^d : K(y/R) > u\}$ we use $(\sqrt{t_1} - \sqrt{t_0})^2 \le (t_1 - t_0)^2 / t_0$ with~\eqref{eq:heat-rem-Zd} and $J_R(y) \ge c_0 u R^{-d}$ on the $O(R^d)$ sites of $\operatorname{supp}(K(\cdot/R))$ to get at most $C s^2 / u$. On $\{y \in \Z^d : K(y/R) \le u\}$ we use $(\sqrt{t_1} - \sqrt{t_0})^2 \le |t_1 - t_0|$ and~\eqref{eq:heat-rem-Zd} to bound the sum by $s\sum_{K(y/R) \le u} |A_{\Z^d} J_R(y)| + C s^2$.

For $\sum_{K(y/R) \le u} |A_{\Z^d} J_R(y)|$ we work on a fixed Euclidean cube enclosing $\operatorname{supp}(K)$ with a unit margin, where $A_{\Z^d} J_R$ is supported for large $R$. By Taylor expansion of centered second differences and $Z_R = R^d(1 + o(1))$, up to $O(R^{-1})$ we bound this sum by a constant times the $R^{-d}$-weighted grid sum of $\sum_{j=1}^d |\partial_j^2 K(y/R)|$ over $\{K(y/R) \le u\}$. On a fixed coordinate line in the cube we let $f \in C_c^\infty(\R)$ be the restriction of $K$ to that line and put $M = 1 + \|f''\|_\infty$. Since $f \ge 0$, Taylor's inequality at $x - f'(x)/M$ gives Glaeser's bound $|f'(x)|^2 \le 2 M f(x)$. We split the segment into $O(1/\delta)$ intervals of length at most $\delta = u^{1/4}$: where $f''$ vanishes or changes sign the third-derivative bound yields $|f''| \le C\delta$, while where $f''$ keeps one sign, $f'$ is monotone, so between the first and last low sites ($f \le u$) the integral of $|f''|$ is at most $2\sqrt{2Mu} = O(\sqrt{u})$ and boundedness and Lipschitz continuity of $f''$ bound the $R^{-1}$-weighted grid sum by that integral plus $C/R$ (including one-site sets). Summing over $O(1/\delta)$ intervals gives $C(\delta + \sqrt{u}/\delta + 1/(R\delta))$ per line; averaging over transverse coordinates proves~\eqref{eq:kac-hellinger}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:kac-swap}]
For two sites $x, y \in \Lambda_L$ we let $\pi$ be the transposition that swaps them, and we put $v_e := J(i-j)/2$ on the ordered bond $e = (i,j)$. If we swap rows and then columns, we get $\sum_e |v_{\pi e} - v_e| \le 2\sum_{z \in \Lambda_L} |J(z) - J(z + x - y)| \le C |x - y| / R$. For a bounded test $\Psi$ of $n$ replicas whose inverse temperatures are at most $\bar{\beta}$ we interpolate the independent Gaussian bond variances. Each bond-variance derivative is half the expectation of the second derivative in that bond, which is a mixed third cumulant of $\Psi$ with two copies of the temperature-weighted spin-product sum on that bond. Once we center all three variables we see that this cumulant has magnitude at most $8 n^2 \bar{\beta}^2 \|\Psi\|_\infty$, so the disorder-averaged expectation of $\Psi$ shifts by at most $4 n^2 \bar{\beta}^2 \|\Psi\|_\infty \sum_e |v_{\pi e} - v_e| \le C_{\bar{\beta}, n} \|\Psi\|_\infty |x-y|/R$, and continuity extends the bound to zero variances. Inside a cube of side $\lfloor \epsilon R \rfloor$ we can map any ordered pair of distinct sites to any other by at most two transpositions at distance $O(\epsilon R)$. Thus the second moments and mixed second moment on the cube and any growing subcube agree up to $C\epsilon + o(1)$, since diagonal pairs add at most a constant times the inverse smaller volume, and when we expand the square we finish the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:kac-mono}]
Given $\epsilon > 0$ we put $t = \lfloor \epsilon R \rfloor$, and for any $A_0 > 0$ we set $W = \lfloor A_0 R^{1+c} \rfloor$. First we prove that on a $W$-cube $D$,
\begin{equation}\label{eq:kac-tiles}
 \frac{1}{\#\{C \subset D\}}\sum_{C \subset D} \E\la |\varphi_C - \varphi_D|^2 \ra \longrightarrow 0,
\end{equation}
where $C$ ranges over all translates of the $t$-cube that lie inside $D$.

As in Section~\ref{sec:array-cavity} we split $\Lambda_L$ into blocks $\cB$ that consist of regular $W$-cubes $\cB_{\mathrm{reg}}$ and irregular boundary blocks of volume $O(NW/L) = o(N)$. Inside each $D \in \cB_{\mathrm{reg}}$ we tile by disjoint $t$-cubes at a fixed offset modulo $t$, retaining whole tiles only. For fixed $\delta, \gamma > 0$ we claim that under the disorder-averaged block-SK model $H_B$, the probability that tiles with $|\varphi_C - \varphi_D| > \delta$ cover at least $\gamma N$ sites is at most $\exp(-c_{\delta,\gamma} N)$ for large $R$, uniformly in the offset.

For the proof of our claim we use that the disorder-averaged law of $n$ replicas under $H_B$ is invariant under independent uniform permutations $(\pi_D)$ inside each block. Before we permute we condition on the spin tuple. For any subset of tiles and signs $s_C \in \{-1, 1\}$ (at most $3^{N/t^d}$ choices), the signed centered tile sum $S(\pi) = \sum_{D, C} s_C \sum_{x \in C} (\varphi_{\pi_D(x)} - \varphi_D)$ has mean zero and shifts by at most $4$ under any within-block transposition. When we reveal $(\pi_D)$ sequentially we get a martingale of at most $N$ steps whose increments are bounded by $4$ (since we couple two completions by a transposition). Azuma's inequality gives us $\Prob_\pi(S(\pi) \ge \delta\gamma N) \le \exp(-\delta^2\gamma^2 N / 32)$, and since $3^{N/t^d} = \exp(N\log 3 / t^d)$ with $t \to \infty$, a union bound yields $\exp(-c_{\delta,\gamma} N)$ for all large $R$.

Now we move our exponential bound from $H_B$ to $H_J$ by the constrained interpolation and Gaussian Poincar\'e argument of Lemma~\ref{lem:macro-dev}. For a small $\eta > 0$ we let $\cA$ be the bad-tile event intersected with $\bigcap_{1 \le i < j \le n} \{|(q^{ij}, (J-B)q^{ij})| \le \eta\}$, where by Proposition~\ref{prop:kac-sync} the overlap complement has vanishing Kac probability. When $\cA \neq \emptyset$, Jensen's inequality and constrained interpolation along $H_\theta = \sqrt{\theta}\,H_J + \sqrt{1-\theta}\,H_B$ ($\theta \in [0,1]$) give
\[
 \E \Phi_J(\cA) \le n p_L(\beta; B) - c_{\delta,\gamma} + C'_{n,\beta}(\eta + R/W).
\]
By~\cite[Theorem~1.1]{AL7/10} we have $0 \le P_\beta - p_L(\beta; B) \le C_\beta W^{-7d/10}$, while Theorem~\ref{thm:main-rate-grad}(a) gives $p_L(\beta; J) \to P_\beta$. If we pick $\eta$ small enough, then we have $\E[\Phi_J(\cA) - n \Phi_J] \le -c_{\delta,\gamma}/2$ for all large $R$ and $L/W$, and the Gaussian Poincar\'e bound $\operatorname{Var}(\Phi_J(\cA) - n \Phi_J) = O_{n,\beta}(1/N)$ forces $\E[G_J^{\otimes n}(\cA)] \to 0$ uniformly in the offset.

Since $\gamma > 0$ is arbitrary, the expected fraction of bad sites in our retained tiles goes to zero, and by translation invariance all regular blocks share one expectation. When we average over offsets we count every contained $t$-cube once up to a boundary fraction $O(t/W)$, and letting $\delta \downarrow 0$ yields~\eqref{eq:kac-tiles}. Finally, for any shift $v$ with $|v|_\infty \le W/3$ a fixed positive fraction of tile positions put both $C$ and $C + v$ inside $D$, so~\eqref{eq:kac-tiles} and translation invariance give $\E\la |\varphi_C - \varphi_{C+v}|^2 \ra \to 0$ uniformly for $|v|_\infty \le W/3$. We pick $A_0$ large enough that $D$ encloses $C, C'$. Any cube of side $\gg t$ matches its contained $t$-tile average up to $O(t/\operatorname{side})$: when sides remain bounded below by a fixed multiple of $R$ we send $R \to \infty$ then $\epsilon \downarrow 0$, whereas when sides are $o(R)$ we compare to a containing $t$-cube via Lemma~\ref{lem:kac-swap}; passing to subsequences of the side-to-range ratios finishes all cases.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:jensen-transfer}]
(a) When $m = 1$, $W_{\{x_1\}} = \beta\sqrt{J(0)/2}\, g_{x_1, x_1}$ is independent of $\sigma$ and cancels from $G_{L,R}$. For general $m \ge 1$, we have $\operatorname{Var}(W_A(\sigma_A)) = \frac{\beta^2}{2}\sum_{u,v\in A} J(u-v) \le \frac{\beta^2 m^2}{2}\|J\|_\infty \le C_{\beta, K}^2 m^2 R^{-d}$. By the relative-entropy and Pinsker bound~\cite[Appendix~B.3]{AL26}, we conclude that $\E\|G_{L,R} - \widetilde{G}_{L,R}\|_{\mathrm{TV}} \le \frac{1}{2}\sup_\sigma \operatorname{Var}(W_A(\sigma))^{1/2} \le C_{\beta, K} m R^{-d/2}$.

(b) Let $\nu$ denote $G_{L,R}^{(-A)}$ extended by independent fair spins on $A$, and put
\[
 W(\sigma) := \sum_{r=1}^m \sigma_{x_r} z_{x_r}(\sigma^{(-A)}) + W_A(\sigma_A),
\]
which is independent of $H_{L,R}^{(-A)}$ with
\[
 \operatorname{Var}(W(\sigma))
 = \beta^2 \sum_{r=1}^m \Big(1 - \sum_{y \in A} J(x_r - y)\Big) + \frac{\beta^2}{2}\sum_{u,v \in A} J(u-v)
 \le m\beta^2.
\]
For any fixed tuple $(\sigma^1,\ldots,\sigma^k)$, we apply Jensen's inequality first to $\exp$ and then to $\log$ (with $\E_W[W(\sigma^i)] = 0$) to obtain
\[
 \E_W\left[\frac{\exp(\sum_{i=1}^k W(\sigma^i))}{\nu(e^W)^k}\right]
 \ge \exp\big(-k\,\E_W[\log\nu(e^W)]\big)
 \ge \exp\big(-k\log\nu(\E_W[e^W])\big)
 \ge e^{-k m \beta^2 / 2}.
\]
We multiply by $E(\sigma^1,\ldots,\sigma^k) \ge 0$, integrate against $\nu^{\otimes k}$, and take expectation over $H_{L,R}^{(-A)}$ to prove~\eqref{eq:jensen-transfer}.
\end{proof}

\section{Auxiliary cavity and two-temperature verifications}\label{app:two-temp}

In this appendix we give the $m$-site auxiliary-replica limit for Theorems~\ref{thm:main-array} and~\ref{thm:main-spins}, the proofs of Lemmas~\ref{lem:two-coord-cav} and~\ref{lem:kac-ibp-vanish}, and the third-label tie argument for~\eqref{eq:kac-min}.

\begin{proof}[Verification of the $m$-site cavity limit in Theorems~\ref{thm:main-array} and~\ref{thm:main-spins}]
Fix $m \ge 1$ (including $m=1$ with $A_n = \{U\}$, $U \sim \mathrm{Unif}(D_0)$ in Theorem~\ref{thm:main-array}, where we average over $U$ throughout), $n_{\mathrm{rep}} \ge 1$, signs $(e_r^a) \in \{-1,1\}^{m n_{\mathrm{rep}}}$, and a bounded continuous cylinder test $T$ of $(R^{ab})_{a<b\le n_{\mathrm{rep}}}$. Under $\widetilde{G}_{L_n, R_n}$, the expectation of $T(R_{D_0}^{\mathrm{red}})\prod_{a=1}^{n_{\mathrm{rep}}}\mathbf{1}\{\sigma_{A_n}^a = e^a\}$ equals
\[
 \widetilde{I}_n
 := \E\Big[(G_{L_n, R_n}^{(-A_n)})^{\otimes n_{\mathrm{rep}}}\big(T(R_{D_0}^{\mathrm{red}}) w_{n_{\mathrm{rep}}} Z_{A_n}^{-n_{\mathrm{rep}}}\big)\Big],
\]
where $w_{n_{\mathrm{rep}}} := 2^{-m n_{\mathrm{rep}}}\exp(\sum_{a,r} e_r^a z_{x_{n,r}}(\sigma^a))$ and $Z_{A_n} := G_{L_n, R_n}^{(-A_n)}[\prod_{r=1}^m \cosh(z_{x_{n,r}})] \ge 1$. We approximate $Z_{A_n}$ using $k_{\mathrm{aux}}$ i.i.d.\ auxiliary replicas $\tau^1,\ldots,\tau^{k_{\mathrm{aux}}} \sim G_{L_n, R_n}^{(-A_n)}$ by setting
\[
 \widehat{Z}_{A_n, k_{\mathrm{aux}}} := \frac{1}{k_{\mathrm{aux}}}\sum_{j=1}^{k_{\mathrm{aux}}}\prod_{r=1}^m \cosh(z_{x_{n,r}}(\tau^j)) \ge 1.
\]
By conditional independence of $z_{x_{n,1}},\ldots,z_{x_{n,m}}$ and $\operatorname{Var}(z_{x_{n,r}}(\sigma) \mid H^{(-A_n)}, \sigma) \le \beta^2$, we obtain
\[
 \E\big[(G_{L_n, R_n}^{(-A_n)})^{\otimes k_{\mathrm{aux}}}|\widehat{Z}_{A_n, k_{\mathrm{aux}}} - Z_{A_n}|^2\big]
 \le \frac{e^{2m\beta^2}}{k_{\mathrm{aux}}},
 \qquad
 \E\big[(G_{L_n, R_n}^{(-A_n)})^{\otimes n_{\mathrm{rep}}}(w_{n_{\mathrm{rep}}}^2)\big]
 \le 4^{-m n_{\mathrm{rep}}} e^{2 n_{\mathrm{rep}}^2 m \beta^2}.
\]
Since $|x^{-n_{\mathrm{rep}}} - y^{-n_{\mathrm{rep}}}| \le n_{\mathrm{rep}}|x-y|$ for $x, y \ge 1$, we have $|\widetilde{I}_n - \widetilde{I}_{n, k_{\mathrm{aux}}}| \le n_{\mathrm{rep}}\|T\|_\infty e^{(n_{\mathrm{rep}}^2+1)m\beta^2} k_{\mathrm{aux}}^{-1/2}$. We let $\cK_{r, \beta^2}$ be the compact set of $r \times r$ positive semidefinite matrices whose diagonal entries are at most $\beta^2$. When we integrate out the $m$ independent Gaussian vectors we get a bounded uniformly continuous function on $\cK_{n_{\mathrm{rep}}+k_{\mathrm{aux}},\beta^2}^m$ that multiplies $T(R_{D_0}^{\mathrm{red}})$. By~\eqref{eq:cav-blk-sync} (for $m=1$) or~\eqref{eq:m-site-sync} (for general $m$) we pass along the subsequence and send $k_{\mathrm{aux}} \to \infty$ via~\cite[Appendix~B.4]{AL26}, which yields~\cite[(4.1)--(4.2)]{AL26} and~\eqref{eq:m-site-reweight}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:two-coord-cav}]
In each coordinate of Section~\ref{subsec:extra-gram} we pad the eigenbasis with zeros in $\ell^2$, and on tied eigenspaces we pick bases measurably when we project the standard coordinate vectors in order. On $B_{\ell^2} \times B_{\ell^2}$ with the weak product topology (which is compact and metrizable) we take a joint subsequential limit $(G_1, G_2)$ of the random probabilities. Since $\sum_{j > k}\lambda_j^2 \le 1/(k+1)$ passes to $(G_1, G_2)$ on finite tail segments, finite-coordinate truncations converge, and independent draws from $(G_1, G_2)$ realize our limiting reduced arrays and all auxiliary-replica averages before we reweight.

Given $(G_1, G_2)$ we let $z(v)$ be a common isonormal Gaussian field on the second coordinate that we construct almost everywhere for $G_1, G_2$ as an orthonormal Gaussian series. Before we average spin weights, each sample carries an independent noise $\zeta_i \sim \mathcal{N}(0, 1 - \|v\|^2)$. When we integrate $e^{e\beta_a(z(v)+\zeta_i)}$ over $\zeta_i$ for $e \in \{-1,1\}$ we obtain $e^{\beta_a^2(1 - \|v\|^2)/2} e^{e\beta_a z(v)}$, so our cavity tilt is proportional to $e^{\beta_a^2(1 - \|v\|^2)/2}\cosh(\beta_a z(v))$ and the spin mean is $\tanh(\beta_a z(v))$. As in~\cite[proof of Lemma~9.5]{AL26}, if we replace each normalizer ($\ge 1$) by an average of $k$ auxiliary $\cosh$ factors then our $L^2$ error is $O(k^{-1/2})$. At fixed $k$ we take the limit since finite Gaussian integrals are continuous and our exponential moments are uniform; when we then send $k \to \infty$ we prove the joint cavity representation while we keep the $u$-coordinate.

By Theorem~\ref{thm:main-array}(a) and~\cite[Lemma~9.6]{AL26} both coordinates of $\widehat{G}_a$ live on spheres of squared radius $Q_a$. Almost surely all distinct same-type absolute overlaps are at most $Q_a$, which extends by density to the squared norm support, yet for any sampled label the supremum of its absolute overlaps with other same-type labels is $Q_a$ and Cauchy--Schwarz forces $\|u\|^2 = \|v\|^2 = Q_a$. Since $\widehat{G}_a$ and $G_a$ are mutually absolutely continuous, the radial factor cancels and we get the displayed formula for $\widehat{G}_a(du,dv)$, while $\E[M_i M_j \mid \cR] = U_{ij}$ follows from~\eqref{eq:local-site}.

Next we check part~(a) and extend~\cite[Lemma~9.5]{AL26}. Around two type-$a$ references whose second coordinates are $v_1, v_2$ we choose fixed numbers $p_1, p_2$ of auxiliary labels from two fresh infinite pools: we take the first labels whose $v$-coordinates lie in open balls $B_{v_1}, B_{v_2}$ of radius $\delta$ around $v_1, v_2$. Those labels are $\cR$-measurable and finite almost surely since same-type $X$-overlaps fix $v$-distances on $S_{Q_a}$. Given $(G_1, G_2, z)$ and the reference, each neighbor is drawn from the normalized restriction of $\widehat{G}_a$ to its ball. If we write $G_{a, B_v}$ for the pre-tilt restriction, then the joint density of a reference $(u, v)$ and neighbor $(u', w')$ relative to $G_a(du,dv) G_{a, B_v}(du', dw')$ is
\[
 \frac{\cosh(\beta_a z(v))\cosh(\beta_a z(w'))}{G_a[\cosh(\beta_a z)]\, G_{a, B_v}[\cosh(\beta_a z)]}.
\]
Both denominator factors are at least $1$. Under our reference Gaussian law the numerator has uniformly bounded second moment, while $\beta_a(z(w') - z(v))$ has fourth moment at most $3\beta_a^4 \delta^4$. By Cauchy--Schwarz our mean squared field difference is $O(\delta^2)$ independent of the ball mass, so any bounded test of both arrays has $L^1$ error $O(\delta)$ times its sup norm. Now we replace $M_1^{p_1} M_2^{p_2}$ by products of distinct neighbor spins, we fix $\vartheta = 2^{-k}$, we pick a finite mesh in $[-Q_a, Q_a]$ finer than half the uniform two-group tolerance at level $Q_a$ along a countable family of accuracies and meshes in our full-measure event of Section~\ref{subsec:two-arrays}, and we choose $\delta > 0$ small enough. When we let $\delta \downarrow 0$ and then $\vartheta \downarrow 0$ we get every conditional moment of $(M_1, M_2)$ given $\cR$, and by compactness we identify its conditional joint law; the branches are independent with no extra sign change at $r = 0$, which has $\mu_a$-measure zero.

For part~(b) we keep the $u$-coordinate in~\cite[(9.10)]{AL26}: given $(G_1, G_2)$ we put $Z_b := G_b[\cosh(\beta_b z)]$ ($b \in \{1,2\}$) and hold $(u_j, v_j)_{j \in I}$ fixed as we differentiate $Z_1^{-n_1} Z_2^{-n_2}\prod_{j \in I} \cosh Y_j$ in the Gaussian field, leaving both Gram arrays fixed. Since covariances are bounded, normalizers are $\ge 1$, and exponential moments are uniform as in~\cite[Lemma~4.3]{AL26}, finite-coordinate projections pass to the limit and give~\eqref{eq:two-array-ibp}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:kac-ibp-vanish}]
For $h_j = |sx + ty|$ we set $\Xi = s Y_1 + t Y_2$, $d_j = s X_{1j} + t X_{2j}$, and $\Psi_r(\lambda) = \E[e^{\lambda \Xi} \mid \cR]$. By Lemma~\ref{lem:two-coord-cav}(a) $\Psi_r(\lambda)$ depends only on $r$, and by symmetry $\Psi_r(\lambda) \ge 1$; tilting by $e^{\lambda \Xi}/\Psi_r(\lambda)$ leaves both arrays' joint law unchanged, and~\eqref{eq:two-array-ibp} applied to $\Xi$ gives~\eqref{eq:kac-ibp} under the tilt with $d_j M_j$ for $h_j$ and $\beta_a^{-1}[\Psi_r'(\lambda)/\Psi_r(\lambda) - \lambda\beta_a^2((s^2+t^2)Q + 2str)]$ for $\beta_a c_h(r)$. As in~\cite[Lemma~9.7]{AL26} we include $j$ in $I$ in~\eqref{eq:two-array-ibp} and apply it to $Y_j$ with test $D_j e^{\lambda \Xi}/\Psi_r(\lambda)$, so $D_j := Y_j - \lambda\beta_a\beta_{a(j)} d_j$ has uniformly bounded second moment under the tilt and $d_j M_j \to |d_j|$ in $L^1$ as $\lambda \to +\infty$. Putting $I = \{1,2\}$ identifies the remainder in $L^1$ as $\beta_a c_h(r)$, proving~\eqref{eq:kac-ibp} for $|sx + ty|$.

For $h_j = (x-y)\tilde{x}$ we apply~\eqref{eq:two-array-ibp} to $(Y_1 - Y_2)M_1$, where the left mean and derivative depend only on $r$ while each $j$ contributes $\beta_a\beta_{a(j)}(X_{1j} - X_{2j})\E[M_1 M_j \mid \cR] = \beta_a\beta_{a(j)}(x-y)\tilde{x}$. Putting $I = \{1,2\}$ gives $\beta_a c_h(r)$, swapping $1$ and $2$ covers $(y-x)\tilde{y}$, and linearity with uniform limits extends~\eqref{eq:kac-ibp} to the whole class.

Finally, suppose $h(x, y, \tilde{x}, \tilde{y})$ is continuous and vanishes at $(0,0,0,0)$, at both references, and on almost every extra same-type label, so $c_h(r) = 0$. For one opposite-type label $j$ of type $b = 3 - a$ we put $T = \mathbf{1}_{\{r\ge\eta\}} h_j$ in~\eqref{eq:kac-ibp} to get $\E[\mathbf{1}_{\{r\ge\eta\}} h_{b+} h_j] = \E[\mathbf{1}_{\{r\ge\eta\}} h_j^2]$, so exchangeability and conditional independence force $h_j$ to be conditionally constant on $\operatorname{supp}(\widehat{G}_b)$. By~\cite[Lemma~9.6]{AL26} (with $0 \in \operatorname{supp}\mu_b$ from~\cite[Theorem~1.1]{Lop26}) any integer $M \ge 1$ admits $M$ points in $\operatorname{supp}(\widehat{G}_b)$ with mutual same-type absolute overlaps at most $1/M$. Their Gram matrix in each coordinate ($u, v$) has operator norm at most $Q_b + 1 \le 2$; summing the four squared projections onto $(u_1, u_2, v_1, v_2)$ yields a support point with arbitrarily small $(x, y, \tilde{x}, \tilde{y})$, so by continuity that constant is $h(0,0,0,0) = 0$.
\end{proof}

\begin{proof}[Verification of the tie case $x = y \neq 0$ for~\eqref{eq:kac-min}]
Suppose $x = y \neq 0$. Inside $\operatorname{supp}\mu_a = [0, Q_a]$~\cite[Theorem~1.1]{Lop26} we pick rational $0 < q_- < q_+ < \min(r, |x|^2)$. By~\cite[Lemma~9.10]{AL26} there are infinitely many oriented type-$a$ labels whose overlaps with reference $1$ and with each other lie in $[q_-, q_+)$. Among the first $k$ of them, the Gram row-sum bound ensures that the mean squared $v$-projection onto $v_j$ satisfies
\[
 \frac{1}{k}\sum_{t=1}^k (v_{i_t} \cdot v_j)^2 \le Q_{a(j)}\Big(\frac{Q}{k} + q_+\Big) < |x|^2
\]
for large $k$. Thus there is a third type-$a$ label whose overlap $s \in (0, r)$ with reference $1$ (and hence with reference $2$ by signed ultrametricity) satisfies $|X_{3j}| < |x|$. If we apply~\eqref{eq:kac-unequal} to $(1, 3)$ and $(2, 3)$ then we get $\tilde{x} = \tilde{y}$ with the common sign of $x$ and $y$, and when we run the same third-label argument with $0 < q_- < q_+ < \min(Q_{a(i)}, |X_{ij}|^2)$ we see that whenever $X_{ij} \neq 0$ we also have $U_{ij} \neq 0$ of the same sign.
\end{proof}

\section{A general form of the sphere identification of Aronow and Lopatto}\label{app:sphere}

Aronow and Lopatto~\cite[Proposition~6.1]{AL26} identify the overlap law on a sphere for the limits of mean-field models. In the proofs of Theorems~\ref{thm:main-array} and~\ref{thm:main-spins} we need the same conclusion for limits of the Kac model. Here we state it at zero field for every array with three properties (P1)--(P3), and we give the proof. The statement and most of the proof are due to Aronow and Lopatto: Steps~1--4 and~6 below follow~\cite[Sections~6.2--6.5 and~6.8]{AL26}, and Step~7 follows the second half of~\cite[Section~6.9]{AL26} up to its last step, which uses Proposition~\ref{prop:sph-scalar}. Proposition~\ref{prop:sph-scalar} and Step~5 replace~\cite[Sections~6.6--6.7]{AL26}. In Section~\ref{subsec:sph-kac} we show how (P1)--(P3) follow from a cavity formula and from spin moments.

\subsection{Setting and statement}\label{subsec:sph-setting}

Fix $t_* > 0$ and a probability measure $\rho$ on $[0, t_*]$. We put $\alpha(t) := \rho([0,t])$ and $\bar\alpha(t) := \int_t^{t_*} \alpha(s)\,ds$, we let $\phi$ solve
\[
 \partial_t \phi = -\tfrac{1}{2}\big(\partial_{xx}\phi + \alpha(t)(\partial_x\phi)^2\big), \qquad \phi(t_*, x) = \log(2\cosh x),
\]
and we let $u := \partial_x\phi$ and $dX_t = \alpha(t)u(t,X_t)\,dt + dB_t$ with $X_0 = 0$. This is the scalar setting of~\cite[Section~2]{AL26} at zero field for $\xi(q) = t_* q^2/2$ in the covariance time $t = t_* q$. We use the following facts. In~\cite{AL26} most of them are stated for the Parisi measure, but their proofs use only that $\rho$ is a probability measure on $[0,t_*]$.
\begin{enumerate}
\item[(F1)] The function $u(t,\cdot)$ is odd, $0 < \partial_x u \le 1$, $|u| < 1$, $u(t_*,x) = \tanh x$, and $u(t,X_t)$ is a martingale. For the diffusion started from $X_t = x$ we have $u(t,x) = \E_{t,x}\tanh X_{t_*}$~\cite[Lemma~2.1 and (2.11)]{AL26}.
\item[(F2)] We have $1 - u(t,x) \le C_* e^{-2x}$ for all $x \in \R$ and $t \in [0,t_*]$, with $C_* = 2e^{4t_*}$, and $1 - u(t,x) \ge e^{-4t_*}e^{-2x}$ for $x \ge 0$~\cite[Lemma~2.3]{AL26}.
\item[(F3)] The law of $X$ has density $\mathsf{D}(B) = \exp\big(\phi(t_*,B_{t_*}) - \int_{[0,t_*]}\phi(s,B_s)\,\rho(ds)\big)$ with respect to Brownian motion $B$~\cite[Lemma~2.4]{AL26}.
\item[(F4)] If $f \in C^1(\R)$ and $|f(x)| + |f'(x)| \le Ce^{c|x|}$, then for $0 \le r \le t_*$~\cite[(2.20)]{AL26}
\[
 \E[X_r f(X_{t_*})] = r\,\E\big[f'(X_{t_*}) + \tanh(X_{t_*})f(X_{t_*})\big] - \int_{[0,t_*]} \min(r,s)\,\E[u(s,X_s)f(X_{t_*})]\,\rho(ds).
\]
\end{enumerate}
For such $f$ we write
\begin{equation}\label{eq:sph-Cf}
 C_f(t) := \E[u(t,X_t)f(X_{t_*})], \qquad 0 \le t \le t_*.
\end{equation}
For $0 \le r \le t_*$ we let $p_r$ be the joint law of $(X^1_{t_*}, X^2_{t_*})$, where $X^1, X^2$ are two copies of $X$ that agree up to time $r$ and are conditionally independent afterwards. For $-t_* \le r < 0$ we let $p_r$ be the image of $p_{|r|}$ under $(x_1,x_2) \mapsto (x_1,-x_2)$.

\begin{theorem}[after Aronow and Lopatto~{\cite[Proposition~6.1]{AL26}}]\label{thm:sphere}
Let $t_*$, $\rho$, $X$, and $p_r$ be as above, and assume the following.
\begin{enumerate}
\item[(P1)] $\mathsf{G}$ is a random probability measure on the sphere $\{\|v\|^2 = t_*\}$ of a separable Hilbert space. Given $\mathsf{G}$, $Y$ is a centered Gaussian field with $\E[Y(v)Y(w) \mid \mathsf{G}] = v \cdot w$, and $\widehat{\mathsf{G}}(dv) := \mathsf{G}[\cosh Y]^{-1}\cosh(Y(v))\,\mathsf{G}(dv)$.
\item[(P2)] Given $(\mathsf{G},Y)$, the vectors $v^1, v^2, \ldots$ are i.i.d.\ from $\widehat{\mathsf{G}}$. We put $T_{ij} := v^i \cdot v^j$ (so $T_{ii} = t_*$), $U_{ij} := |T_{ij}|$, $W_i := Y(v^i)$, and $M_i := \tanh W_i$, and we let $\cA_n$ be the completed sigma-field of $(T_{ij})_{1 \le i < j \le n}$.
\item[(P3)] For every $m \ge 1$ and all distinct $i, j \le m$, the conditional law of $W_i$ given $\cA_m$ is the law of $X_{t_*}$, and the conditional law of $(W_i,W_j)$ given $\cA_m$ is $p_{T_{ij}}$.
\end{enumerate}
Then almost surely, for every $n \ge 1$ and all distinct labels $i,j,k$:
\begin{enumerate}
\item[(a)] $\displaystyle \mathrm{Law}(U_{1,n+1} \mid \cA_n) = \frac{1}{n}\,\rho + \frac{1}{n}\sum_{j=2}^n \delta_{U_{1j}}$. In particular, $U_{12}$ has law $\rho$.
\item[(b)] $U_{jk} \ge \min(U_{ij}, U_{ik})$.
\item[(c)] If $T_{ij} \neq 0$ and $T_{ik} \neq 0$, then $T_{jk} \neq 0$ and $\operatorname{sgn} T_{jk} = \operatorname{sgn} T_{ij}\,\operatorname{sgn} T_{ik}$.
\end{enumerate}
\end{theorem}

In our applications $\rho$ is the image of $\mu_\beta$ under $q \mapsto \beta^2 q$, whose support is an interval that starts at $0$~\cite[Theorem~1.1]{Lop26}. Step~7 of the proof is not needed there. We include it so that the theorem holds for every $\rho$.

\subsection{The scalar functions determine a measure away from time zero}\label{subsec:sph-scalar}

\begin{proposition}\label{prop:sph-scalar}
Let $0 < b \le t_*$ and let $\lambda$ be a finite signed Borel measure on $[b,t_*]$ such that $\int C_f\,d\lambda = 0$ for $f(x) = \sinh(\theta x)$ and every $\theta > 0$. Then $\lambda = 0$.
\end{proposition}

\begin{proof}
We write $\bar{u} := 1 - u \in (0,2)$ and $B^* := \sup_{s \le t_*}|B_s|$. We let $c, C \in (0,\infty)$ be constants that may change from line to line and may depend on $t_*, \rho, b, \lambda$, and $\varepsilon$ below, but not on $\theta$, $t$, or $x$.

\emph{Step 1: second-order tail.} Put $c_1(t) := 2\exp(2(t_*-t) - 2\bar\alpha(t))$. We claim that
\begin{equation}\label{eq:sph-tail}
 \big|\bar{u}(t,x) - c_1(t)e^{-2x}\big| \le C e^{-4x} \qquad (x \in \R,\ 0 \le t \le t_*).
\end{equation}
We start $X$ from $X_t = x$ and write $\mathsf{b}_s := B_s - B_t$. Since $0 \le \alpha \le 1$ and $|u| < 1$, we have $X_s \ge x - t_* + \mathsf{b}_s$ for $t \le s \le t_*$. By (F1), $\bar{u}(t,x) = \E_{t,x}[2/(1+e^{2X_{t_*}})]$, and $|2/(1+e^{2y}) - 2e^{-2y}| \le 2e^{-4y}$ for every real $y$, so $|\bar{u}(t,x) - 2\E_{t,x}e^{-2X_{t_*}}| \le 2\E_{t,x}e^{-4X_{t_*}} \le Ce^{-4x}$. Since $\alpha u = \alpha - \alpha\bar{u}$,
\[
 e^{-2X_{t_*}} = e^{-2x - 2\bar\alpha(t) - 2\mathsf{b}_{t_*}}\,e^{w}, \qquad
 w := 2\int_t^{t_*}\alpha(s)\bar{u}(s,X_s)\,ds .
\]
Here $0 \le w \le 4t_*$, and (F2) gives $w \le 2C_*\int_t^{t_*}e^{-2X_s}\,ds$. As $0 \le e^w - 1 \le we^w$, we obtain
\[
 \E_{t,x}\big|e^{-2X_{t_*}} - e^{-2x-2\bar\alpha(t)-2\mathsf{b}_{t_*}}\big|
 \le C\int_t^{t_*}\E\big[e^{-2x-2\mathsf{b}_{t_*}}\,e^{-2x+2t_*-2\mathsf{b}_s}\big]\,ds \le Ce^{-4x}.
\]
Since $\E e^{-2\mathsf{b}_{t_*}} = e^{2(t_*-t)}$, this proves~\eqref{eq:sph-tail}. The function $c_1$ is continuous, and $c_1 \ge 2$ because $\bar\alpha(t) \le t_* - t$.

\emph{Step 2: the condition for one $\theta$.} The process $-X$ has the same law as $X$ and $u(t,\cdot)$ is odd, so $\E[\sinh(\theta X_{t_*})u(t,X_t)] = \E[e^{\theta X_{t_*}}u(t,X_t)]$. We use (F3), shift $B$ by the Cameron--Martin formula to $W_s := \theta s + B_s$, and cancel $e^{\theta^2 t_*/2}$. With $\lambda_0 := \lambda([b,t_*])$ the hypothesis becomes
\begin{equation}\label{eq:sph-one-theta}
 \lambda_0\,\E[\mathsf{D}(W)] = \int \E\big[\mathsf{D}(W)\bar{u}(t,W_t)\big]\,\lambda(dt) \qquad (\theta > 0).
\end{equation}

\emph{Step 3: linearization on $[\varepsilon,t_*]$.} Fix $\varepsilon \in (0,b)$. We put $h(s,x) := \int_x^\infty \bar{u}(s,y)\,dy$. Since $\partial_x\phi = 1 - \bar{u}$, we have $\phi(s,x) = x + \zeta(s) + h(s,x)$, where $\zeta(s) := \phi(s,0) - h(s,0)$ is continuous. By (F2) and $\bar{u} < 2$ we have $0 \le h(s,x) \le \frac{1}{2}C_*e^{-2x}$ and $h(s,x) \le \frac{1}{2}C_* + 2\max(-x,0)$. Put $\zeta_* := \zeta(t_*) - \int_{[\varepsilon,t_*]}\zeta\,d\rho$ and
\[
 \widetilde{\mathsf{D}}(W) := \exp\bigg(-\int_{[0,\varepsilon)}\phi(s,W_s)\,\rho(ds) + W_{t_*} - \int_{[\varepsilon,t_*]}W_s\,\rho(ds) + \zeta_*\bigg).
\]
Then $\mathsf{D} = \widetilde{\mathsf{D}}e^{\mathsf{r}}$ with $\mathsf{r} := h(t_*,W_{t_*}) - \int_{[\varepsilon,t_*]}h(s,W_s)\,\rho(ds)$, so $|\mathsf{r}| \le \sup_{\varepsilon \le s \le t_*}h(s,W_s)$. For $s \in [\varepsilon,t_*]$ we have $W_s \ge \theta\varepsilon - B^*$, hence $|\mathsf{r}| \le \frac{1}{2}C_*e^{-2\theta\varepsilon+2B^*}$ and also $|\mathsf{r}| \le \frac{1}{2}C_* + 2B^*$. Therefore
\begin{equation}\label{eq:sph-lin}
 |e^{\mathsf{r}} - 1| \le |\mathsf{r}|e^{|\mathsf{r}|} \le Ce^{-2\theta\varepsilon}e^{4B^*}.
\end{equation}

\emph{Step 4: the main term.} Put $p := \rho([0,\varepsilon))$, $\ell := (t_*-\varepsilon) - \int_{[\varepsilon,t_*]}(s-\varepsilon)\,\rho(ds)$, and $\mathsf{g} := (B_{t_*}-B_\varepsilon) - \int_{[\varepsilon,t_*]}(B_s-B_\varepsilon)\,\rho(ds)$. Then $W_{t_*} - \int_{[\varepsilon,t_*]}W_s\,\rho(ds) = pW_\varepsilon + \theta\ell + \mathsf{g}$, and $\mathsf{g}$ is centered Gaussian and independent of $(B_s)_{s \le \varepsilon}$. The function $\gamma(t) := \operatorname{Cov}(\mathsf{g}, B_t-B_\varepsilon)$ is continuous on $[\varepsilon,t_*]$. For $t \in [b,t_*]$ we write $W_t = W_\varepsilon + \theta(t-\varepsilon) + (B_t-B_\varepsilon)$, and the Gaussian exponential moment gives exactly
\begin{equation}\label{eq:sph-main}
 \E\big[\widetilde{\mathsf{D}}(W)e^{-2W_t}\big] = Q_\theta\,e^{-2\theta t}\,e^{2(t-\varepsilon)-2\gamma(t)},
\end{equation}
\[
 Q_\theta := e^{\zeta_*+\theta\ell+\frac{1}{2}\operatorname{Var}(\mathsf{g})+2\theta\varepsilon}\,
 \E\bigg[\exp\bigg(-\int_{[0,\varepsilon)}\phi(s,W_s)\,\rho(ds) + (p-2)W_\varepsilon\bigg)\bigg] > 0 .
\]
The point is that $Q_\theta$ does not depend on $t$. Let $d_\theta$ be the value of $\widetilde{\mathsf{D}}$ at the path $s \mapsto \theta s$. Since $|\partial_x\phi| \le 1$, the function $\log\widetilde{\mathsf{D}}$ is Lipschitz in the supremum norm with constant $p + 1 + \rho([\varepsilon,t_*]) = 2$, so $d_\theta e^{-2B^*} \le \widetilde{\mathsf{D}}(W) \le d_\theta e^{2B^*}$. By~\eqref{eq:sph-main} at $t = b$, the ratio of $Q_\theta$ and $\E[\widetilde{\mathsf{D}}(W)e^{-2B_b}]$ does not depend on $\theta$. Hence
\begin{equation}\label{eq:sph-Q}
 c\,d_\theta \le Q_\theta \le C\,d_\theta \qquad (\theta > 0).
\end{equation}

\emph{Step 5: errors.} Let $t \in [b,t_*]$. Then $\bar{u}(t,W_t) \le C_*e^{-2\theta t+2B^*}$, and $e^{-4W_t} \le e^{-2\theta(t+\varepsilon)}e^{4B^*}$ because $t \ge \varepsilon$. We split $\mathsf{D}\bar{u} - c_1\widetilde{\mathsf{D}}e^{-2W_t} = \widetilde{\mathsf{D}}\big((e^{\mathsf{r}}-1)\bar{u} + (\bar{u} - c_1e^{-2W_t})\big)$ and use~\eqref{eq:sph-tail}, \eqref{eq:sph-lin}, and~\eqref{eq:sph-Q} to get
\[
 \Big|\E\big[\mathsf{D}(W)\bar{u}(t,W_t)\big] - c_1(t)\E\big[\widetilde{\mathsf{D}}(W)e^{-2W_t}\big]\Big|
 \le Ce^{-2\theta(t+\varepsilon)}\,\E\big[\widetilde{\mathsf{D}}(W)e^{6B^*}\big] \le CQ_\theta e^{-2\theta(b+\varepsilon)} .
\]
With $k(t) := c_1(t)e^{2(t-\varepsilon)-2\gamma(t)}$, which is continuous and positive on $[b,t_*]$ and does not depend on $\theta$, \eqref{eq:sph-one-theta} and~\eqref{eq:sph-main} give
\begin{equation}\label{eq:sph-laplace}
 \lambda_0\,\frac{\E[\mathsf{D}(W)]}{Q_\theta} = \int e^{-2\theta t}k(t)\,\lambda(dt) + O\big(e^{-2\theta(b+\varepsilon)}\big) \qquad (\theta > 0).
\end{equation}
Since $e^{\mathsf{r}} \ge e^{-C_*/2-2B^*}$, we have $\E[\mathsf{D}(W)] \ge c\,d_\theta \ge c\,Q_\theta$. The right-hand side of~\eqref{eq:sph-laplace} tends to $0$ as $\theta \to \infty$ because $b > 0$. Hence $\lambda_0 = 0$, and
\begin{equation}\label{eq:sph-laplace-small}
 \bigg|\int e^{-2\theta t}k(t)\,\lambda(dt)\bigg| \le Ce^{-2\theta(b+\varepsilon)} \qquad (\theta > 0).
\end{equation}

\emph{Step 6: uniqueness.} Let $\nu$ be the restriction of $k\lambda$ to $[b,b+\varepsilon)$. The part of $k\lambda$ on $[b+\varepsilon,t_*]$ contributes at most $Ce^{-2\theta(b+\varepsilon)}$ to the integral in~\eqref{eq:sph-laplace-small}. Hence the entire function $E(z) := \int e^{2z(b+\varepsilon-t)}\,\nu(dt)$ is bounded on $(0,\infty)$. It has exponential type and is bounded by the total variation of $\nu$ on $\{\operatorname{Re} z \le 0\}$. By the Phragm\'en--Lindel\"of principle in the first and in the fourth quadrant, $E$ is bounded, so $E$ is constant by Liouville's theorem. As $z \to -\infty$ along the reals, $E(z) \to 0$ by dominated convergence, because $t < b+\varepsilon$ for $|\nu|$-almost every $t$. Thus $E = 0$, so $\nu = 0$ by uniqueness of the Laplace transform. Since $k > 0$, $\lambda$ vanishes on $[b,b+\varepsilon) \cap [b,t_*]$.

We take $\varepsilon = b/2$. Then $\lambda$ lives on $[3b/2,t_*]$, or $\lambda = 0$ if $3b/2 > t_*$, and we repeat the argument with $3b/2$ in place of $b$. After finitely many rounds the left end exceeds $t_*$, so $\lambda = 0$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:sphere}}{C.1}}\label{subsec:sph-proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
We set $\operatorname{sgn}(0) := 0$. All identities between conditional expectations hold almost surely. Since there are countably many labels and since the two sides of~\eqref{eq:sph-cross} and~\eqref{eq:sph-diag} below are continuous in $\theta$ for $f = \sinh(\theta\,\cdot)$ under a fixed regular conditional law, one null set serves all labels and all $\theta > 0$.

\emph{Step 1: integration by parts.} Let $F$ be bounded and $\cA_n$-measurable, let $i, j \le n$, and let $f \in C^1(\R)$ satisfy $|f(x)| + |f'(x)| \le Ce^{c|x|}$. Then
\begin{equation}\label{eq:sph-ibp}
 \E[F\,W_if(W_j)] = \E\bigg[F\bigg(T_{ij}f'(W_j) + f(W_j)\sum_{\ell=1}^n T_{i\ell}M_\ell - n\,f(W_j)T_{i,n+1}M_{n+1}\bigg)\bigg].
\end{equation}
This is~\cite[(6.12)]{AL26}, and the proof there applies. Given $\mathsf{G}$, the vectors $v^1,\ldots,v^n$ have density $Z^{-n}\prod_{\ell \le n}\cosh Y(v^\ell)$ relative to $\mathsf{G}^{\otimes n}$, where $Z := \mathsf{G}[\cosh Y] \ge 1$. We fix the vectors and integrate by parts in $Y$. The derivative of $f$ gives the first term, the factors $\cosh Y(v^\ell)$ give the second, and $Z^{-n}$ gives the third, where the additional replica $v^{n+1}$ represents an average over $\widehat{\mathsf{G}}$. All fields have variance $t_*$ and $Z \ge 1$, so the exponential moments of $W_1,\ldots,W_{n+1}$ are bounded uniformly over finite-dimensional projections of $Y$, and we may pass from projections to $Y$.

\emph{Step 2: overlap identities.} For bounded Borel $C : [0,t_*] \to \R$ and $0 \le r \le t_*$ put
\begin{equation}\label{eq:sph-K}
 (\cK C)(r) := \bar\alpha(r)C(r) + r\,C(t_*) - \int_{[0,t_*]}\min(r,s)\,C(s)\,\rho(ds).
\end{equation}
For odd $f$ we extend $C_f$ to $H_f(r) := \operatorname{sgn}(r)C_f(|r|)$ and put $K_f(r) := \operatorname{sgn}(r)(\cK C_f)(|r|)$ for $|r| \le t_*$. By (F1), (F4), and conditional independence of the two paths after time $|r|$~\cite[(6.14)--(6.16)]{AL26},
\[
 \int \tanh(x_1)f(x_2)\,p_r(dx_1,dx_2) = H_f(r), \qquad
 \int x_1f(x_2)\,p_r(dx_1,dx_2) - r\,\E f'(X_{t_*}) = K_f(r).
\]
We evaluate~\eqref{eq:sph-ibp} by (P3), where we condition the last term first on $\cA_{n+1}$. For odd $f$ this gives~\cite[(6.17)--(6.18)]{AL26}
\begin{equation}\label{eq:sph-cross}
 n\,\E[T_{i,n+1}H_f(T_{j,n+1}) \mid \cA_n] = \sum_{\ell=1}^n T_{i\ell}H_f(T_{j\ell}) - K_f(T_{ij}) \qquad (i,j \le n),
\end{equation}
and for $i = j$
\begin{equation}\label{eq:sph-diag}
 n\,\E[U_{i,n+1}C_f(U_{i,n+1}) \mid \cA_n] = \int_{[0,t_*]} s\,C_f(s)\,\rho(ds) + \sum_{\ell \le n,\,\ell \neq i}U_{i\ell}C_f(U_{i\ell}).
\end{equation}

For $f = \sinh(\theta\,\cdot)$ we have $C_f(t_*) = \E[\tanh(X_{t_*})\sinh(\theta X_{t_*})] > 0$, and we put $C_\theta := C_f/C_f(t_*)$ and $\delta_\theta := 1 - C_\theta$. By~\cite[Lemma~6.3]{AL26}, whose proof uses only (F1)--(F3), the function $C_\theta$ is continuous and strictly increasing with $C_\theta(0) = 0$ and $C_\theta(t_*) = 1$, and as $\theta \to \infty$
\begin{equation}\label{eq:sph-sep}
 C_\theta(r) \to 1 \quad (0 < r \le t_*), \qquad \frac{\delta_\theta(s)}{\delta_\theta(t)} \to 0 \quad (0 \le t < s \le t_*).
\end{equation}
We divide~\eqref{eq:sph-diag} by $C_f(t_*)$ and let $\theta \to \infty$. With $m_1 := \int s\,\rho(ds) = t_* - \bar\alpha(0)$ we get
\begin{equation}\label{eq:sph-mean}
 n\,\E[U_{i,n+1} \mid \cA_n] = m_1 + \sum_{\ell \le n,\,\ell \neq i}U_{i\ell}.
\end{equation}

\emph{Step 3: signs.} Let $n = 2$ and work on $\{r > 0\}$, where $r := U_{12}$ and $\varsigma := \operatorname{sgn}T_{12}$. We multiply~\eqref{eq:sph-cross} for $(i,j) = (1,2)$ by $\varsigma$ and normalize:
\[
 2\,\E[\varsigma T_{13}\operatorname{sgn}(T_{23})C_\theta(U_{23}) \mid \cA_2] = t_*C_\theta(r) + r - (\cK C_\theta)(r).
\]
Since $\int\min(r,s)\,\rho(ds) = \int_0^r(1-\alpha(s))\,ds = r - \bar\alpha(0) + \bar\alpha(r)$, we have $(\cK C_\theta)(r) \to \bar\alpha(0)$ as $\theta \to \infty$. The right-hand side therefore tends to $m_1 + r$, which is $2\,\E[U_{13} \mid \cA_2]$ by~\eqref{eq:sph-mean}. Hence $\E[U_{13} - \varsigma T_{13}\operatorname{sgn}(T_{23}) \mid \cA_2] = 0$. The integrand is nonnegative, so it vanishes almost surely. If $T_{13} \neq 0$, then $T_{23} \neq 0$ and $\operatorname{sgn}T_{23} = \varsigma\operatorname{sgn}T_{13}$. By exchangeability this proves~(c).

\emph{Step 4: ultrametricity.} Let $n = 2$, $r := U_{12} > 0$, $x := U_{13}$, and $y := U_{23}$. By Step~3, $\varsigma T_{13}H_f(T_{23}) = x\,C_f(y)$ and $\varsigma T_{23}H_f(T_{13}) = y\,C_f(x)$. We add~\eqref{eq:sph-diag} for $i = 1,2$, subtract $\varsigma$ times~\eqref{eq:sph-cross} for $(1,2)$ and $(2,1)$, and use $t_* - r - \bar\alpha(r) = \int(s-r)^+\,\rho(ds)$. This gives
\begin{equation}\label{eq:sph-ultra}
 \E\big[(x-y)(C_\theta(x)-C_\theta(y)) \mid \cA_2\big] = \int_{(r,t_*]}(s-r)\big(C_\theta(s)-C_\theta(r)\big)\,\rho(ds) \le t_*\,\delta_\theta(r).
\end{equation}
If $r = t_*$, then the right-hand side is $0$, and $x = y$ because $C_\theta$ is strictly increasing. Let $0 < r < t_*$ and divide by $\delta_\theta(r)$. On the event where $x \neq y$ and $z := \min(x,y) < r$, we put $w := \max(x,y)$. The integrand on the left becomes $(w-z)(\delta_\theta(z)-\delta_\theta(w))/\delta_\theta(r)$, which tends to $\infty$ by~\eqref{eq:sph-sep}. By the conditional Fatou lemma this event has probability $0$. If ultrametricity fails for a triple, then its three values have a unique minimum, and we can relabel the triple so that $r$ is one of the two larger values. Then $r > 0$, $x \neq y$, and $\min(x,y) < r$, which we have excluded. This proves~(b).

\emph{Step 5: levels above a positive old overlap.} Let $\Pi_n$ be a regular conditional law of $U_{1,n+1}$ given $\cA_n$, and put
\begin{equation}\label{eq:sph-eta}
 \eta_n := n\,\Pi_n - \rho - \sum_{j=2}^n\delta_{U_{1j}},
\end{equation}
which is a signed measure on $[0,t_*]$ of total mass $0$. We claim that for $n \ge 2$, almost surely, if $U_{1j} > 0$ for some $2 \le j \le n$, then $\eta_n = 0$ on $(U_{1j},t_*]$.

By relabeling we may take $j = 2$. Put $r := U_{12}$, and assume $0 < r < t_*$ since otherwise there is nothing to prove. We write $x := U_{1,n+1}$, $y := U_{2,n+1}$, $x_\ell := U_{1\ell}$, and $y_\ell := U_{2\ell}$ for $3 \le \ell \le n$, and $C := C_f$ with $f = \sinh(\theta\,\cdot)$. We multiply~\eqref{eq:sph-cross} for $(i,j) = (2,1)$ by $\operatorname{sgn}T_{12}$. By~(c), $\operatorname{sgn}(T_{12})T_{2\ell}H_f(T_{1\ell}) = y_\ell C(x_\ell)$, also if one factor vanishes, since then both overlaps vanish. The two terms $r\,C(t_*)$ cancel, and we obtain
\[
 n\,\E[y\,C(x) \mid \cA_n] = (t_*-\bar\alpha(r))C(r) + \int\min(r,s)C(s)\,\rho(ds) + \sum_{\ell=3}^n y_\ell C(x_\ell).
\]
By~\eqref{eq:sph-diag} for $i = 1$,
\[
 n\,\E[x\,C(x) \mid \cA_n] = \int s\,C(s)\,\rho(ds) + r\,C(r) + \sum_{\ell=3}^n x_\ell C(x_\ell).
\]
By~(b), if $x > r$ then $y = r$, if $x < r$ then $y = x$, and if $x = r$ then $y \ge r$. In all three cases
\[
 (x-y)C(x) = (x-r)^+C(x) - (y-r)\mathbf{1}_{\{x=r\}}C(r),
\]
and the same holds for every pair $(x_\ell,y_\ell)$. When we subtract the two identities we get
\begin{equation}\label{eq:sph-atom}
 \int_{(r,t_*]}(s-r)\,C_f(s)\,\eta_n(ds) = \mathsf{c}\,C_f(r),
\end{equation}
\[
 \mathsf{c} := n\,\E[(y-r)\mathbf{1}_{\{x=r\}} \mid \cA_n] - (t_*-r-\bar\alpha(r)) - \sum_{\ell=3}^n(y_\ell-r)\mathbf{1}_{\{x_\ell=r\}}.
\]
The number $\mathsf{c}$ does not depend on $\theta$. Hence the finite signed measure $\lambda(ds) := (s-r)\mathbf{1}_{(r,t_*]}(s)\,\eta_n(ds) - \mathsf{c}\,\delta_r(ds)$ on $[r,t_*]$ satisfies the hypothesis of Proposition~\ref{prop:sph-scalar} with $b = r$. Thus $\lambda = 0$, and since $s - r > 0$ on $(r,t_*]$, the claim follows.

\emph{Step 6: proof of~(a) if $\rho((0,\varepsilon)) > 0$ for every $\varepsilon > 0$.} Fix $n \ge 1$ and a rational $\tau \in (0,t_*)$. We put $q := U_{1,n+1}$ and $\psi_\theta(s) := s\,\delta_\theta(s)/\int s'\delta_\theta(s')\,\rho(ds')$, where the denominator is positive. We subtract the normalized~\eqref{eq:sph-diag} from~\eqref{eq:sph-mean} for $i = 1$ and get for every $m \ge 1$
\begin{equation}\label{eq:sph-psi}
 m\,\E[\psi_\theta(U_{1,m+1}) \mid \cA_m] = 1 + \sum_{j=2}^m\psi_\theta(U_{1j}).
\end{equation}
Put $D_n := 1 + \sum_{j=2}^n\psi_\theta(U_{1j}) \ge 1$ and $\Pi_n^\tau := \Pi_n((\tau,t_*])$. We exchange the labels $n+1$ and $n+2$ and apply~\eqref{eq:sph-psi} with $m = n+1$:
\[
 \E[\psi_\theta(q)\,\Pi_{n+1}^\tau \mid \cA_n] = \E[\mathbf{1}_{\{q>\tau\}}\psi_\theta(U_{1,n+2}) \mid \cA_n] = \frac{1}{n+1}\,\E[\mathbf{1}_{\{q>\tau\}}(D_n + \psi_\theta(q)) \mid \cA_n].
\]
By~\eqref{eq:sph-eta}, $(n+1)\Pi_{n+1}^\tau = \eta_{n+1}((\tau,t_*]) + n\,\Pi_n^\tau - \eta_n((\tau,t_*]) + \mathbf{1}_{\{q>\tau\}}$. We insert this, and we use $\E[\psi_\theta(q) \mid \cA_n] = D_n/n$ from~\eqref{eq:sph-psi} with $m = n$. After cancellation
\begin{equation}\label{eq:sph-transfer}
 \E\big[\psi_\theta(q)\,\eta_{n+1}((\tau,t_*]) \mid \cA_n\big] = \frac{D_n}{n}\,\eta_n((\tau,t_*]).
\end{equation}
If $0 < q \le \tau$, then $\eta_{n+1}((\tau,t_*]) = 0$ by Step~5 with $n+1$ old replicas. If $q = 0$, then $\psi_\theta(q) = 0$. Moreover $|\eta_{n+1}((\tau,t_*])| \le n+1$. Since $D_n \ge 1$, we get $|\eta_n((\tau,t_*])| \le n(n+1)\sup_{[\tau,t_*]}\psi_\theta$. By assumption we can choose $0 < a_0 \le s < \tau$ with $\rho([a_0,s]) > 0$, and since $\delta_\theta$ is decreasing,
\[
 \sup_{[\tau,t_*]}\psi_\theta \le \frac{t_*\,\delta_\theta(\tau)}{a_0\,\rho([a_0,s])\,\delta_\theta(s)} \longrightarrow 0 \qquad (\theta \to \infty)
\]
by~\eqref{eq:sph-sep}. So $\eta_n((\tau,t_*]) = 0$ for every rational $\tau \in (0,t_*)$, and $\eta_n = 0$ on $(0,t_*]$. Its total mass is $0$, hence $\eta_n = 0$, which is~(a).

\emph{Step 7: proof of~(a) if $\rho((0,\varepsilon)) = 0$ for some $\varepsilon > 0$.} If $\rho = \delta_0$, then~\eqref{eq:sph-mean} with $n = 1$ gives $\E U_{12} = 0$, all overlaps between distinct replicas vanish, and~(a) holds. Otherwise $a_* := \inf(\operatorname{supp}\rho \cap (0,t_*]) > 0$. Let $\ell_{12}$ be the law of $U_{12}$. We subtract the normalized~\eqref{eq:sph-diag} from~\eqref{eq:sph-mean} for $n = 1$ and get $\int s\,\delta_\theta\,d\ell_{12} = \int s\,\delta_\theta\,d\rho \le t_*\,\delta_\theta(a_*)$. For $0 < a_0 \le s < a_*$ this implies $a_0\,\ell_{12}([a_0,s])\,\delta_\theta(s) \le t_*\,\delta_\theta(a_*)$, so $\ell_{12}([a_0,s]) = 0$ by~\eqref{eq:sph-sep}. Hence $\ell_{12}((0,a_*)) = 0$. By exchangeability, almost surely neither the old overlaps nor $\Pi_n$ charge $(0,a_*)$, so $\eta_n$ lives on $\{0\} \cup [a_*,t_*]$. By~\eqref{eq:sph-diag}, $\int s\,C_f(s)\,\eta_n(ds) = 0$ for $f = \sinh(\theta\,\cdot)$ and every $\theta > 0$. Proposition~\ref{prop:sph-scalar} with $b = a_*$ and $\lambda(ds) = s\,\eta_n(ds)$ on $[a_*,t_*]$ shows that $\eta_n = 0$ on $[a_*,t_*]$. Its total mass is $0$, so it has no atom at $0$ either, and $\eta_n = 0$.
\end{proof}

\subsection{From spin moments to the hypotheses of Theorem~\texorpdfstring{\ref{thm:sphere}}{C.1}}\label{subsec:sph-kac}

We now show how (P1)--(P3) follow from a cavity formula on the unit ball and from spin moments. Proposition~\ref{prop:sph-restrict} collects what we need from~\cite[Propositions~4.6 and~5.4--5.6]{AL26}. The arguments are those of Aronow and Lopatto. We write them out because they state the results for the limits of mean-field models, and we use them for limits of the Kac model.

Fix $\beta > 1$. In this subsection $(u,X)$ is the scalar pair of Section~\ref{subsec:sph-setting} for $t_* = \beta^2$ and for $\rho$ the image of $\mu_\beta$ under $q \mapsto \beta^2 q$, and $\Gamma(q) := \E[u(\beta^2 q, X_{\beta^2 q})^2]$ for $0 \le q \le 1$. Since $\alpha = 1$ on $[\beta^2 Q, \beta^2]$, we have $u(t,x) = \tanh x$ for $t \ge \beta^2 Q$. For $S \in [Q,1]$ the restriction of $(u,X)$ to $[0,\beta^2 S]$ is therefore the scalar pair for $t_* = \beta^2 S$ and the same $\rho$. We write $\Sigma_S := \{v \in \ell^2 : \|v\|^2 = S\}$, so $\Sigma_Q$ is the sphere $S_Q$ of Section~\ref{subsec:model}.

Let $G$ be a random probability measure on the unit ball of $\ell^2$. Given $G$, let $Y$ be a centered Gaussian field with $\E[Y(v)Y(w) \mid G] = \beta^2(v \cdot w)$, and put
\begin{equation}\label{eq:sph-ball}
 \widehat{G}(dv) := \frac{a_0(v)\cosh(Y(v))}{G[a_0\cosh Y]}\,G(dv), \qquad a_0(v) := e^{\beta^2(1-\|v\|^2)/2}.
\end{equation}
Given $(G,Y)$, let $v^1, v^2, \ldots$ be i.i.d.\ from $\widehat{G}$, and given these vectors let $\epsilon^1, \epsilon^2, \ldots$ be independent signs with means $M_i := \tanh Y(v^i)$. We put $R_{ij} := v^i \cdot v^j$ for $i \neq j$ and $q_i := \|v^i\|^2$, and we let $\cR$ be the completed sigma-field of $(R_{ij})_{i<j}$. For $S \in [Q,1]$ we put $E_S := \{G(\Sigma_S) > 0\}$, and on $E_S$ we let $G_S$ and $\widehat{G}_S$ be the normalized restrictions of $G$ and $\widehat{G}$ to $\Sigma_S$. Conditionally on $E_S$ we sample $(G,Y)$ and then replicas independently from $\widehat{G}_S$. We consider three assumptions.
\begin{enumerate}
\item[(A1)] For every group size $k$ and every $\delta > 0$ there is $\eta > 0$ such that almost surely, for all one-group and two-group constructions of Section~\ref{subsec:macro-dev} with rational parameters, all their monomials $P_0$, and all ordered tuples $\tau = (i_1,\ldots,i_\ell)$ of distinct labels, we have $|\E[P_0(\epsilon^{i_1},\ldots,\epsilon^{i_\ell}) \mid \cR] - c_*| \le \delta$ on the event $\{|R_{i_a i_b} - M_{ab}| < \eta \text{ for all } a < b\}$, where $(M_{ab})$ is the overlap matrix of the construction.
\item[(A2)] $\E[F\epsilon^1\epsilon^2] = \E[F R_{12}]$ for every bounded Borel function $F$ of finitely many overlaps.
\item[(A3)] $\E[R_{12}^2] = \int q^2\,\mu_\beta(dq)$.
\end{enumerate}

\begin{proposition}[after Aronow and Lopatto~{\cite[Propositions~4.6 and~5.4--5.6]{AL26}}]\label{prop:sph-restrict}
In the setting above, the following hold.
\begin{enumerate}
\item[(a)] Assume \textup{(A1)}, and let $S \in [Q,1]$ with $\Prob(E_S) > 0$. Conditionally on $E_S$, the hypotheses \textup{(P1)--(P3)} of Theorem~\ref{thm:sphere} hold for $t_* = \beta^2 S$, $\rho$ as above, the image $\mathsf{G}$ of $G_S$ under $v \mapsto \beta v$, and replicas from $\widehat{G}_S$.
\item[(b)] Assume \textup{(A1)--(A3)}. Then $G(\Sigma_Q) = \widehat{G}(\Sigma_Q) = 1$ almost surely.
\end{enumerate}
\end{proposition}

\begin{proof}
The density in~\eqref{eq:sph-ball} is positive and finite $G$-almost everywhere, because $a_0 \ge 1$ on the unit ball and $\E[G[a_0\cosh Y] \mid G] = e^{\beta^2/2}$. Hence $G$ and $\widehat{G}$ are mutually absolutely continuous almost surely.

\emph{Step 1: laws of the magnetizations.} We claim that, for distinct $i, j$ and every fixed deterministic $S \in [0,1]$, almost surely
\begin{equation}\label{eq:sph-mag}
\begin{aligned}
 \mathrm{Law}(M_i \mid \cR) &= \mathrm{Law}\big(u(\beta^2 q, X_{\beta^2 q})\big)\big|_{q = q_i}, \\
 \mathrm{Law}(M_i, M_j \mid \cR) &= \mathrm{Law}\big(u(\beta^2 S, X^1_{\beta^2 S}), \pm u(\beta^2 S, X^2_{\beta^2 S})\big) \quad \text{on } \{q_i = q_j = S\}.
\end{aligned}
\end{equation}
Here $X^1, X^2$ are copies of $X$ that agree up to time $\beta^2|R_{ij}|$ and are conditionally independent afterwards, and $\pm$ is $-$ if $R_{ij} < 0$ and $+$ if $R_{ij} \ge 0$. This is~\cite[(4.15)--(4.16)]{AL26}, and we recall why it holds. First, $q_i$ is $\cR$-measurable. Indeed, for i.i.d.\ samples from any random probability measure on the unit ball, \cite[(4.7)]{AL26} expresses $q_i$ as a countable supremum of functions of the off-diagonal overlaps. Since $\|v^j - v^i\|^2 = q_i + q_j - 2R_{ij}$, the event $\{\|v^j - v^i\| < \varepsilon\}$ is $\cR$-measurable as well. Second, let $w$ be drawn from $\widehat{G}$ conditioned on the ball of radius $\varepsilon$ around $v^i$. Then
\[
 \E\big|\tanh Y(w) - \tanh Y(v^i)\big|^2 \le C_\beta\varepsilon^2
\]
by~\cite[Lemma~4.5]{AL26}, whose proof uses only~\eqref{eq:sph-ball}. Now let $a, b \ge 0$ be integers. In two further independent sequences of replicas from $\widehat{G}$ we take the first $k := \max(a,b,2)$ vectors within distance $\varepsilon$ of $v^i$ and of $v^j$, respectively. Such vectors exist almost surely. Let $\cR^+ \supset \cR$ be the completed sigma-field of all overlaps of the enlarged family. It determines which labels are taken. Up to an error $O(\varepsilon)$ in $L^1$ we may replace $M_i^aM_j^b$ by the product of the magnetizations of $a$ vectors near $v^i$ and $b$ vectors near $v^j$. Given all vectors and $(G,Y)$, this product is the conditional mean of the corresponding product of distinct spins. On $\{q_i = q_j = S\}$ all mutual overlaps of the selected vectors are within $2\varepsilon$ of $S$ or of $R_{ij}$. The enlarged family has the same sampling law as the original one, so (A1) holds for it with $\cR^+$ in place of $\cR$, and also for labels that $\cR^+$ selects. We use it at rational parameters near $(R_{ij},S)$ and then condition on $\cR$. This and the continuity of $c_*$ in the parameters~\cite[Lemma~3.2]{AL26} give $\E[M_i^aM_j^b \mid \cR] = c(P_0;R_{ij},S)$ on this event, as $\varepsilon \downarrow 0$ and then $\delta \downarrow 0$. In the same way $\E[M_i^a \mid \cR] = c(P_0;q_i)$ without a condition on $q_i$. By the definition of $c_*$ in Section~\ref{subsec:macro-dev} these are the moments of the laws in~\eqref{eq:sph-mag}, and moments determine a law on $[-1,1]$ or on $[-1,1]^2$.

\emph{Step 2: proof of~(a).} On $\Sigma_S$ the factor $a_0$ is constant and cancels, so on $E_S$
\[
 \widehat{G}_S(dv) = \frac{\cosh(Y(v))}{G_S[\cosh Y]}\,G_S(dv).
\] The event $E_S$ depends only on $G$. Hence conditioning on $E_S$ does not change the Gaussian law of $Y$ given $G$, and the field at $\beta v$ has covariance $\beta^2(v \cdot w) = (\beta v)\cdot(\beta w)$. This is (P1), and (P2) is the sampling rule. For (P3), let $w_S := \widehat{G}(\Sigma_S)$. Up to a null set, $E_S = \{w_S > 0\}$. By the law of large numbers $w_S = \lim_n n^{-1}\sum_{i \le n}\mathbf{1}_{\{q_i = S\}}$, so $w_S$ is $\cR$-measurable. Let $F$ be a bounded Borel function of the overlaps of the first $m$ replicas, let $\psi$ be bounded and Borel on $\R^2$, and let $i, j \le m$ be distinct. By dominated convergence and since $w_S^m$ is the conditional probability that the first $m$ replicas lie in $\Sigma_S$,
\[
 \E\big[\mathbf{1}_{E_S}\widehat{G}_S^{\otimes m}\big(F\,\psi(Y(v^i),Y(v^j))\big)\big]
 = \lim_{\delta \downarrow 0}\E\bigg[\mathbf{1}_{\{w_S \ge \delta\}}\,w_S^{-m}\prod_{k=1}^m\mathbf{1}_{\{q_k = S\}}\;F\,\psi(Y(v^i),Y(v^j))\bigg].
\]
All factors in front of $\psi$ are $\cR$-measurable. On $\{q_i = q_j = S\}$ we have $Y(v^i) = \operatorname{arctanh}M_i$, and $u(\beta^2 S,\cdot) = \tanh$ because $S \ge Q$. By~\eqref{eq:sph-mag} we may therefore replace $\psi(Y(v^i),Y(v^j))$ by $\int\psi\,dp_{\beta^2R_{ij}}$. Since $F$ is arbitrary and $T_{ij} = \beta^2R_{ij}$, this is the second statement of (P3), and the first follows in the same way from the first line of~\eqref{eq:sph-mag}.

\emph{Step 3: the possible norms.} From now on we assume (A1)--(A3). We integrate by parts as in~\eqref{eq:sph-ibp}, now with $\widehat{G}$ from~\eqref{eq:sph-ball}, with one replica, and with $f = \tanh$. The factor $a_0$ does not depend on $Y$, and the diagonal term is $q_1$~\cite[Lemma~4.3]{AL26}. Since $\tanh' + \tanh^2 = 1$, (A2) with $F = R_{12}$ and (A3) give
\[
 \E[Y(v^1)M_1] = \beta^2\,\E[q_1] - \beta^2\,\E[R_{12}M_1M_2] = \beta^2\,\E[q_1] - \beta^2\int s^2\,\mu_\beta(ds).
\]
We put $\mathsf{m}_q := u(\beta^2 q, X_{\beta^2 q})$ and $\mathsf{J}(q) := \beta^2 q - \E[\mathsf{m}_q\operatorname{arctanh}\mathsf{m}_q]$. By~\eqref{eq:sph-mag}, applied to truncations of $x \mapsto x\operatorname{arctanh}x$, the left-hand side is $\beta^2\,\E[q_1] - \E[\mathsf{J}(q_1)]$, so $\E[\mathsf{J}(q_1)] = \beta^2\int s^2\,\mu_\beta(ds)$. By~\cite[Lemma~5.3]{AL26}, which concerns only the scalar pair of $\mu_\beta$, we have $\mathsf{J}(q) < \beta^2\int s^2\,\mu_\beta(ds)$ for $q < Q$ and equality for $Q \le q \le 1$. Hence $q_1 \ge Q$ almost surely.

Next we show that $\Gamma(q_1) = q_1$. By (A2), $\E[\epsilon^i\epsilon^j \mid \cR] = R_{ij}$ for all distinct labels, and this extends to labels that the overlaps select. We take two selected replicas near $v^1$ as in Step~1. Their overlap is within $2\varepsilon$ of $q_1$, and by (A1) it is within $2\delta$ of $c(P_0;q_1) = \Gamma(q_1)$ for $P_0 = \epsilon^1\epsilon^2$ and small $\varepsilon$. We let $\varepsilon \downarrow 0$ and then $\delta \downarrow 0$. Since $|u| < 1$ we have $\Gamma(1) < 1$, so $q_1 \in \{Q\} \cup Z_+$ almost surely with $Z_+ := \{s \in (Q,1) : \Gamma(s) = s\}$. The function $\Gamma(s) - s$ is real analytic on $(Q,1)$ and has a negative limit at $1$, so $Z_+$ is countable~\cite[proof of Proposition~5.4]{AL26}. Since $v^1$ has law $\widehat{G}$ given $(G,Y)$, almost surely $\widehat{G}$ and hence $G$ is carried by the spheres $\Sigma_S$ with $S \in \{Q\} \cup Z_+$.

\emph{Step 4: proof of~(b).} Suppose that $\Prob(E_S) > 0$ for some $S \in Z_+$. By~(a) and Theorem~\ref{thm:sphere}, conditionally on $E_S$ the overlap $|R_{12}|$ of two replicas from $\widehat{G}_S$ has law $\mu_\beta$, so $|R_{12}| \le Q$ almost surely. Choose $\varepsilon > 0$ with $2\varepsilon^2 < S - Q$. Since $\Sigma_S$ is separable, some ball of radius $\varepsilon$ has positive $\widehat{G}_S$-mass. Two replicas in this ball satisfy $R_{12} = S - \frac{1}{2}\|v^1-v^2\|^2 \ge S - 2\varepsilon^2 > Q$. So $R_{12} > Q$ with positive probability, a contradiction. Hence $\Prob(E_S) = 0$ for every $S$ in the countable set $Z_+$, and~(b) follows from Step~3.
\end{proof}

\end{document}